\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=135mm,textheight=202mm,centering,headheight=17pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{24,45,68}
\definecolor{sea}{RGB}{3,93,91}
\definecolor{rust}{RGB}{151,66,30}
\hypersetup{pdftitle={Sharp dimension bounds for graphically local Euclidean embeddings},pdfauthor={},pdfsubject={Edge distances, approximate Gram dimension and aspect ratio},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{F}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doo}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Sharp dimension bounds for\\[4pt] graphically local Euclidean embeddings\par}
\end{center}

\begin{abstract}
Given $n$ points in $\R^d$, preserve the lengths of the edges of a graph of maximum degree at most $\Delta$ within a factor $1+\eps$. The images of nonadjacent points may coincide. For $3\le\Delta<n$ and $0<\eps\le1$ the worst minimum dimension has order
\[
 \min\big\{d,\sqrt{n\Delta},
       \eps^{-2}\log(2+\eps^2\sqrt{n\Delta})\big\}.
\]
This answers Question 3.7 of Jain and Tu. At degree three, replacing $n$ by $\sqrt n$ in the global bound is necessary even inside the logarithm.

If all input distances are between $1$ and a fixed $\Phi\ge160$, with unrestricted input dimension, the answer becomes
\[
 \min\big\{L,\eps^{-2}\log(2+\eps^2L)\big\},
 \qquad L=\min\{\sqrt{n\Delta},\Delta/\eps\},
\]
up to factors depending on $\Phi$. This also holds for every fixed $\Phi>1$ above a degree threshold depending on $\Phi$. We give further bounds when $\Phi$ varies.

For real and complex orthonormal frames we determine the cost of approximating the cross Gram matrices in operator norm. A finite random process protects directions of large conditional weight. The lower bounds use fourth moments on graphs of copies and a description of the small displacements between copies. For every fixed $\Phi>1$ and sufficiently small positive error, a single linear map can require order $\log n$ dimensions even on a matching.
\end{abstract}
\clearpage
\thispagestyle{plain}
\tableofcontents
\clearpage
\section{The dimension laws}\label{main}

For a finite set $X=\{x_1,\ldots,x_n\}\subset\R^d$ and a simple graph $H$ on its labels, let an admissible map into $\R^m$ be a choice of $y_i$ such that
\begin{equation}\label{local}
 \|x_i-x_j\|\le\|y_i-y_j\|\le(1+\eps)\|x_i-x_j\|
 \qquad (ij\in E(H)).
\end{equation}
This is the graphically local distortion convention of Jain and Tu \cite{JT} after a common rescaling. The points in $X$ are distinct. The $y_i$ need satisfy no other inequalities. The map need not be linear or injective. A single space must work for all the edges.

Write $M^d(n,\Delta,\eps)$ for the maximum of the least such $m$ over the inputs and graphs with maximum degree at most $\Delta$. Dropping $d$ allows arbitrary Euclidean input dimension. A subscript $\Phi$ requires
\[
  1\le\|x_i-x_j\|\le\Phi\quad\text{for every }i\ne j,
\]
including nonedges. Translation and uniform scaling make this the usual aspect ratio restriction. We use $M_\Phi$ with unrestricted input dimension. All dimensions, widths and degree bounds are integers. Throughout the main results $3\le\Delta\le n-1$. Write
\[
 S=\sqrt{n\Delta},\qquad
 F_\eps(u)=\min\{u,\eps^{-2}\log(2+\eps^2u)\},
 \qquad F_0(u)=u.
\]
All logarithms are natural unless indicated. The signs $\lesssim$ and $\asymp$ allow absolute factors, with dependence indicated by subscripts.

\begin{theorem}[Unrestricted aspect ratio]\label{mainM}
For $d\ge1$ and $0\le\eps\le1$,
\[
 M^d(n,\Delta,\eps)\asymp \min\{d,F_\eps(S)\}.
\]
The upper bound is attained up to an absolute factor by a linear map, including at zero error.
\end{theorem}

At fixed degree three and $d\ge n$, taking $\eps=n^{-1/2}$ gives local dimension of order $\sqrt n$ and global dimension of order $n$. A more sensitive example takes $\eps^2=(\log n)/\sqrt n$. Then the two dimensions have respective orders
\[
 \frac{\sqrt n\log\log n}{\log n}\qquad\text{and}\qquad \sqrt n .
\]
Thus imposing a cap $\sqrt n$ on the global answer does not give a sharp estimate. The argument inside the logarithm changes. These examples give the negative answer to \cite[Question~3.7]{JT} in the bounded-degree setting. The global comparisons here follow by taking $\Delta=n-1$.

\begin{theorem}[Fixed aspect ratio]\label{mainB}
For every fixed $\Phi>1$, set
\[
 \gamma=\min\{1,\Phi^2-1\},\qquad p_\Phi=1+\lceil1/\gamma\rceil.
\]
For $0\le\eps\le1$ write $L=\min\{S,\Delta/\eps\}$, taking $\Delta/0=+\infty$. If $\Delta\ge 8p_\Phi-1$, then
\[
 M_\Phi(n,\Delta,\eps)\asymp_\Phi F_\eps(L).
\]
For $\Phi\ge160$ the estimate holds for every $\Delta\ge3$.
\end{theorem}

In particular, for fixed $\Phi\ge160$ the degree-three answer has order $\min\{\sqrt n,1/\eps\}$. NuShen \cite[Theorem~9.1]{BD} proved the existence of a bound independent of $n$ at positive tolerance, answering \cite[Question~3.8]{JT}. Theorem~\ref{mainB} determines the order in the indicated ranges. The dependence of the constants on $\Phi$ matters. Even the qualitative behavior of exact realizations changes when $\Phi$ approaches one.

\begin{theorem}[Small spread]\label{mainE}
For $\Phi\ge1$ set $\delta=(\Phi^2-1)/(\Phi^2+1)$. If $\Delta\delta\le1/2$, then
\[
 \Delta\le M_\Phi(n,\Delta,0)\le3(\Delta+1).
\]
The upper bound holds for arbitrary edge lengths in $[1,\Phi]$ without an input realization. If $\Delta\delta\ge24$, then
$M_\Phi(n,\Delta,0)\asymp_\Phi S$.
\end{theorem}

Indeed $p_\Phi\le3/\gamma$ and $\delta\le\gamma$, so the last assertion follows from Theorem~\ref{mainB}. Thus the critical degree for unbounded exact dimension as $n$ grows is of order $1/(\Phi-1)$ as $\Phi\downarrow1$. We leave the transition constant open.

\subsection{Cross Gram matrices}

Let $\F$ be $\R$ or $\C$. A frame of width $r_v$ here is a linear isometry $X_v:\F^{r_v}\to\F^d$. The input dimension $d$ is arbitrary and common to all vertices. Require $1\le r_v\le r$, and seek frames $Y_v:\F^{r_v}\to\F^m$. Let $G_{\F}(n,\Delta,r,\eps)$ denote the worst least $m$ with
\begin{equation}\label{additive}
 \|Y_u^*Y_v-X_u^*X_v\|_{\op}\le\eps\qquad (uv\in E(H)).
\end{equation}
For $P_{\F}$ replace \eqref{additive} by the proportional condition
\begin{equation}\label{prop}
 Y_u^*Y_v=\theta_{uv}X_u^*X_v,\qquad
                  1-\eps\le\theta_{uv}\le1 .
\end{equation}
The multipliers are real. Every zero block in \eqref{prop} stays zero. Each edge has the same tolerance, without a separately designated set of exact comparisons.

\begin{theorem}[Frames of varying widths]\label{mainG}
In either field and with $L$ as in Theorem~\ref{mainB},
\[
 P_{\F}\asymp rL\qquad (0\le\eps\le1).
\]
For $0<\eps\le1/2$,
\begin{equation}\label{fformula}
 G_{\F}\asymp\min\big\{rL,\eps^{-2}\big(r+\log(2+\eps^2 L)\big)\big\}.
\end{equation}
At $\eps=0$ both quantities have order $rS$.
\end{theorem}

For $r=1$ the additive answer has order $F_\eps(L)$. For a wide frame the logarithmic term can disappear. For instance if $r\ge\log(2+\Delta)$ then $G_{\F}\asymp r\min\{L,\eps^{-2}\}$ in the stated positive range. Thus $r$ times the scalar answer can exceed the cost for a whole frame by a logarithmic factor.

\subsection{When the aspect ratio grows}

The constants in the next statement are absolute. Set
\[
 L_\Phi=\min\{S,\Delta\Phi^2/\eps\},\qquad
 A=\eps^2 S,\qquad b=\sqrt\eps\,\Phi.
\]
The factor $\Phi^2$ enters the second term defining $L_\Phi$.

\begin{theorem}[Variable aspect ratio]\label{mainV}
There are absolute $C_0,C_1>1$ and $\eps_0>0$ such that if $\Phi\ge C_0$ and $0<\eps\le\eps_0$, then
\begin{equation}\label{var1}
 F_\eps(L_\Phi)\lesssim M_\Phi(n,\Delta,\eps)
             \lesssim \min\{L_\Phi,F_\eps(S)\}.
\end{equation}
If also $b\ge C_1$, then
\begin{equation}\label{var2}
 M_\Phi(n,\Delta,\eps)\gtrsim
          \min\{F_\eps(S),\eps^{-2} b\log\Delta\}.
\end{equation}
Consequently $M_\Phi\asymp F_\eps(S)$ once
\begin{equation}\label{sufficientPhi}
 \Phi\ge C\min\left\{1+\sqrt{\eps S/\Delta},
    \frac{1+\log(2+A)/\log\Delta}{\sqrt\eps}\right\}
\end{equation}
for a sufficiently large absolute $C$.
\end{theorem}

The two sides of \eqref{var1} match when $\eps^2L_\Phi\le1$ or $L_\Phi=S$. For fixed small $\eps$ and degree three, \eqref{var2} supplies a lower bound growing linearly with $\Phi$ until it reaches the unrestricted order. We do not determine $M_\Phi$ throughout the intervening range.

\subsection{Linearity at fixed aspect}

Write $M^{\rm lin}_\Phi$ for the variant of $M_\Phi$ requiring one linear map on the ambient space, still with unrestricted input dimension. Allowing a common translation of the output has no effect.

\begin{theorem}[Linear maps]\label{mainLin}
For each fixed $\Phi>1$ there exists $c_\Phi>0$ such that for $1\le\Delta<n$ and $0\le\eps\le c_\Phi$,
\[
 M^{\rm lin}_\Phi(n,\Delta,\eps)\asymp_\Phi F_\eps(S).
\]
The lower bound is witnessed on graphs whose connected components have at most $2\Delta$ vertices. The degree-one examples are matchings with possible isolated vertices.
\end{theorem}

Every such graph admits an arbitrary exact map in dimension at most $2\Delta-1$ by realizing components separately. Thus even at a fixed aspect ratio arbitrarily close to one, a single linear map can require unbounded dimension at a fixed positive tolerance.

\subsection{Proof guide}

Sections~\ref{background}--\ref{unrestricted} prove Theorem~\ref{mainM}. The lower bound there can be read separately from the frame arguments. The same finite coding lemma is used again in Sections~\ref{flower} and~\ref{tails}.

The frame upper bounds use two forms of control. Section~\ref{shrink} finds proportional frames and proves the small-spread assertion. Sections~\ref{entropy}--\ref{addUpper} bound the additive errors by a process which treats frequent tests differently from infrequent ones. Sections~\ref{moment}--\ref{flower} give matching lower bounds. Section~\ref{fixed} converts unit-vector comparisons to distances with bounded aspect. Sections~\ref{long}--\ref{tails} keep quantitative control of the aspect ratio. Section~\ref{linear} proves Theorem~\ref{mainLin} directly from the comparison table.

\section{Comparison with earlier results}\label{background}

\subsection{Which pairs matter?}

Global dimension reduction goes back to Johnson and Lindenstrauss \cite{JL}. For a set of $n$ points the classical upper bound is $O(\eps^{-2}\log n)$, with an elementary random projection proof given by Dasgupta and Gupta \cite{DG}. In comparing lower bounds it matters whether the map must be linear, whether its law is chosen in advance, and whether the input can depend on the target dimension. See Larsen and Nelson \cite{LNL,LN} for the distinction between linear and general maps, and Burr, Gao and Knoll \cite{BGK} for the distributional problem. We always give the map access to the entire configuration and graph.

Lower bounds from almost orthogonal vectors, as in Alon \cite{Alon}, are especially natural when the input is a simplex. To see the limitation for the present problem, properly color a graph of degree at most $\Delta$ by $\Delta+1$ colors. Put the colors at the vertices of a regular simplex of the required side length in $\R^\Delta$. This realizes the equilateral metric on every tested pair exactly, irrespective of the order of the graph. The distinction from the unit-distance graph dimension studied by Frankl, Kupavskii and Swanepoel \cite{FKS} is that multiple original vertices may be sent to one output point. The sharp logarithmic obstruction below will require multiple input directions whose mutual inner products convey information.

Abraham, Bartal and Neiman \cite{ABN,ABN2} studied local embeddings with guarantees for metric neighborhoods. In the present problem the graph may omit all the short distances and consist entirely of selected long ones. Schechtman and Shraibman \cite[Theorem~11]{SS} gave a graph obstruction under a noncontraction condition on all pairs. That additional condition rules out the coloring argument. Another setting is that of Jain, Pham and Vuong \cite{JPV}, where dimension reduction for a matching objective motivates the question of controlling graph edges. Preserving an optimum over matchings can require much less information than preserving every weight.

Jain and Tu \cite[Theorem~3.2 and Corollary~3.6]{JT} established the force of degree three for arbitrary maps under \eqref{local}. Their reduction replaces each point by nearby copies, distributes comparisons among the copies and constrains each cluster by a graph of small diameter. In particular they obtained a lower bound of order $\eps^{-2}\log n$ in a range of errors polynomially above the small-error threshold specified there. We use their reduction principle. For unbounded aspect we may make clusters arbitrarily small, so paths suffice. The accounting in Lemma~\ref{minor} allows the degree and input dimension to vary and retains zero error. In the bounded-aspect problem, making clusters arbitrarily small is forbidden.

\subsection{Rank and information}

Exact realizations of graphs have been studied through forbidden minors by Belk and Connelly \cite{BC} and Belk \cite{Belk}. Laurent and Varvitsiotis \cite{LV} introduced the Gram dimension, which is the scalar real zero-error version of our frame problem for a fixed graph. Their work on universal rigidity and completions \cite{LV2} treats uniqueness questions for such data. Here a realization can be very far from unique. The exact upper estimates below are instances of the Barvinok--Pataki rank principle \cite{Bar,Pat}. So, Ye and Zhang \cite{SYZ} studied approximate rank reduction for systems of positive semidefinite constraints.

The size parameter for global Euclidean dimension reduction is
$F_\eps(n)$. Alon and Klartag \cite{AK} established the sharp lower estimate using compression, with a matching bipartite inner product bound. Jain \cite[Theorems~1.1 and~1.2]{Jain} obtained the full upper bound by halving the rank while controlling quadratic forms. His estimate depends on the number of forms divided by the square of the target rank. We include a finite sign-walk proof of this ingredient in Section~\ref{rank}. The idea of halting motion in certain linear directions also occurs in discrepancy minimization, in particular in Lovett and Meka \cite{LM}.

The lower estimate for Theorem~\ref{mainM} can be obtained by transporting the Alon--Klartag bound with Lemma~\ref{minor}. We give an argument directly because the same comparison table, made tolerant of a small fraction of incorrect entries, will serve for both frame and distance bounds. Compression of all pairwise distances, as studied for example by Indyk and Wagner \cite{IW}, and dimension reduction have different output requirements. Our descriptions only reconstruct a table of inner products. They need not give distances satisfying any metric constraints.

\subsection{The common-frame estimates}

The starting point for our bounded-aspect results is NuShen's \emph{Boundary Domains III} \cite{BD}. We specify the dependence in some detail.
\begin{itemize}
\item Theorem~3.1 there gives proportional shrinkage in terms of the sum of the widths at a vertex and its neighbors. Corollary~5.2 gives an exact rank bound. Theorem~9.1 gives the two metric upper bounds
\[
 O\left((\Delta+1)\left(1+\frac{\Phi^2-1}{\eps}\right)\right),
 \qquad O\left(\frac{\Phi^2\log(2\Delta)}{\eps^2}\right).
\]
In particular no dependence on $n$ is needed at fixed positive tolerance and bounded aspect. We rederive the first estimate. We record the second for comparison only.
\item Theorem~2.1 there allows designated exact comparisons in components of bounded size and treats fixed degree. The lower examples use copies connected by bounded-degree graphs. We use the graphs of Lemmas~6.1 and~6.2 there and the signed simplices of Lemma~7.1. We supply proofs. The fourth moment estimate below lets many independent directions share the same copies while retaining the optimal dependence on degree.
\item Lemma~9.2 there controls local maps by centering increments with a conditional distribution at a vertex. In Sections~\ref{entropy} and~\ref{motion} we use conditional centering with a separate cutoff for each incidence, move frames directly, and remove the cost of frequent tests from the logarithm. The resulting logarithm involves $\eps\Delta$. The restriction by $\eps^2 S$ comes independently from Jain's theorem.
\end{itemize}

Throughout, the upper bounds are existence statements. None of the results assumes that the graph or the images must be produced before the tested directions are specified.

\section[Rank reduction]{Rank reduction for edge directions}\label{rank}

We use the Frobenius norm $\|D\|_{\HS}^2=\tr(D^*D)$ and the corresponding real inner product $\operatorname{Re}\tr(D^*E)$. The notation $A\preceq B$ means that $B-A$ is positive semidefinite.

\begin{lemma}[Extreme rank]\label{extreme}
In a nonempty compact set cut out of the real positive semidefinite cone by $q$ affine equations, some point has rank $k$ with $k(k+1)/2\le q$. For the complex Hermitian cone the corresponding bound is $k^2\le q$, counting real equations.
\end{lemma}
\begin{proof}
Take a maximizer of the squared Frobenius norm. Strict convexity makes it an extreme point. In the range of a rank $k$ matrix, the symmetric perturbations have dimension $k(k+1)/2$, and Hermitian perturbations have real dimension $k^2$. If this exceeds $q$, a nonzero perturbation in the common homogeneous kernel can be added and subtracted with small coefficients. Positivity is preserved because the original matrix is positive definite on its range. This contradicts extremality.
\end{proof}

For distances let $V$ be the span of the tested differences $u_e=x_i-x_j$. We may assume there is at least one edge. Consider positive semidefinite operators $B$ on $V$ satisfying
\[
 u_e^T B u_e=\|u_e\|^2\qquad(e\in E(H)).
\]
The identity operator is feasible. Let $A=\sum_e u_eu_e^T$, positive definite on $V$. Then $\lambda_{\min}(A)\tr B\le\tr(AB)=\sum_e\|u_e\|^2$, so the feasible set is compact. Lemma~\ref{extreme} gives rank at most $\sqrt{2|E(H)|}\le S$. Project onto $V$, apply the positive square root of this $B$, and identify its range with a Euclidean space. This single linear map preserves every tested distance exactly.

For frames use the Gram matrix of all columns. Fix the diagonal blocks to the prescribed identity matrices and the tested blocks to their original values. The trace is fixed. The number of real conditions is at most $2r^2(n+|E(H)|)$ over either field, so
\begin{equation}\label{frameexact}
 P_{\F}(n,\Delta,r,0)=G_{\F}(n,\Delta,r,0)\lesssim rS.
\end{equation}

\subsection{A finite proof of the rank-halving estimate}

We give details to keep track of the dependence on the test count. The contraction lemma is the statement of \cite[Proposition~3.1]{Jain} up to an absolute constant. In place of the continuous process in that proof we use bounded sign increments and take a compactness limit at the end.

\begin{lemma}[Jain's contraction]\label{contraction}
Let $w_1,\ldots,w_B$ be unit vectors in $\R^k$, $k,B\ge1$. There is a real symmetric contraction $Q$ with at least $k/4$ eigenvalues in $\{-1,1\}$ counted with multiplicity, such that
\[
 \max_i|w_i^TQw_i|\le
           C\sqrt{\frac{\log(3+B/k^2)}{k}} .
\]
\end{lemma}
\begin{proof}
Write $T=64/k$ and $\lambda=\sqrt{80T\log(3+B/k^2)}$. Use $N$ steps of size parameter $h=T/N$ with $\xi=k\sqrt h<\min\{1,\lambda\}/2$. Start at $Q_0=0$. At every state freeze the eigenspaces for eigenvalues of absolute value at least $1-\xi$. Also freeze the tests with $|w_i^T Q_j w_i|\ge\lambda-\xi$. If the frozen eigenspaces have total dimension at least $k/4$ or the number of frozen tests is at least $k^2/16$, keep the matrix constant from now on.

Otherwise let $\mathcal V$ be the vector space of real symmetric matrices vanishing on the frozen eigenspaces and satisfying $w_i^THw_i=0$ for all frozen tests. The unfrozen spectral space has dimension greater than $3k/4$. Hence
\[
 a=\dim\mathcal V\ \ge\ \frac{9k^2}{32}-\frac{k^2}{16}
   =\frac{7k^2}{32}.
\]
Choose a Frobenius orthonormal basis $H_1,\ldots,H_a$ of $\mathcal V$ given the past and take fresh, independent fair signs $\sigma_s$. Set
\[
 Q_{j+1}=Q_j+\sqrt h\sum_{s=1}^a\sigma_s H_s .
\]
The increment has Frobenius norm $\sqrt{ha}\le\xi$, hence operator norm at most $\xi$. Each previously frozen eigenvector remains an eigenvector with the same eigenvalue. On the complement of the full frozen space the active part has spectrum within $[-1+\xi,1-\xi]$ before the increment. Thus the new matrix is a contraction. Frozen tests retain their values and all tests stay within $[-\lambda,\lambda]$. These facts also show the freezing conditions persist, including at the final state.

The conditional mean increase of $\|Q_j\|_{\HS}^2$ at any active step is $ha$. The final squared norm is at most $k$, so the probability of taking all $N$ steps actively is at most
\[
 \frac{k}{T(7k^2/32)}=\frac1{14}.
\]
For a fixed test the squared coefficients $\ip{w_iw_i^T}{H_s}^2$ sum to at most one by Bessel's inequality. Using $\cosh u\le e^{u^2/2}$, its scalar increment has conditional exponential moment at parameter $z$ at most $e^{hz^2/2}$, including after stopping. Iterating and optimizing $z$ gives
\[
 \Prob\{|w_i^TQ_Nw_i|\ge\lambda-\xi\}
       \le 2e^{-\lambda^2/(8T)} .
\]
Every test frozen during the walk still meets the threshold at the final step. The expected number of frozen tests is therefore at most $2B(3+B/k^2)^{-10}$. By Markov's inequality the probability of freezing at least $k^2/16$ tests is at most
\[
 32(B/k^2)(3+B/k^2)^{-10}<1/4.
\]
With positive probability the final matrix has at least $k/4$ eigenvalues of absolute value at least $1-\xi$. Choose such a matrix for each sufficiently large $N$. By compactness a subsequence converges, and continuity of singular values gives the conclusion.
\end{proof}

\begin{lemma}[Rank halving, Jain \cite{Jain}]\label{half}
For unit vectors $u_1,\dots,u_B\in\R^{2l}$ there is a linear map into $\R^l$ whose squared norms on all these vectors differ from one by at most
\[
 C\sqrt{\frac{\log(2+B/l^2)}{l}} .
\]
\end{lemma}
\begin{proof}
Let $\eta$ denote the bound in Lemma~\ref{contraction} with $k=l$. If $\eta\ge1/10$, use the zero map and enlarge the final constant. Otherwise, as long as the current dimension $k$ is greater than $l$, normalize the current nonzero vectors and apply that lemma. One of $I\pm Q$ has kernel of dimension at least $k/8$. Apply its positive square root and identify the range with a smaller Euclidean space. Every current squared norm is multiplied by a number in $[1-\eta,1+\eta]$. At most six repetitions suffice since $2(7/8)^6<1$. All vectors stay nonzero, and multiplying the factors gives the claimed bound. Pad the final range if necessary.
\end{proof}

\begin{proposition}[Iteration]\label{iterate}
For $B$ nonzero vectors in any $\R^d$, a linear map into $\R^m$ can make all relative squared norm errors at most $C\eta_m$ whenever
\[
 \eta_m=\sqrt{\frac{\log(2+B/m^2)}m}
\]
is below a sufficiently small absolute constant.
\end{proposition}
\begin{proof}
Pad the input space to a dyadic multiple $2^j m$ of $m$. Apply Lemma~\ref{half} at each successive halving to the normalized current vectors. A step ending in dimension $2^i m$ has relative squared norm error at most $C2^{-i/2}\eta_m$. The sum of these bounds is $O(\eta_m)$ and is smaller than $1/2$ by assumption. No normalization is singular. The product of the upper factors is at most the exponential of the sum. The product of the lower factors is at least one minus the sum.
\end{proof}

We will use the elementary rescaling observation that if all tested squared distances differ from their inputs by at most a relative $\eps/3$, $0<\eps\le1$, multiplying the output by $(1-\eps/3)^{-1/2}$ gives \eqref{local}. Indeed
\[
 \frac{1+\eps/3}{1-\eps/3}\le 1+\eps\le(1+\eps)^2.
\]
For the directions $x_i-x_j$ on tested edges we have $B\le S^2$. Take
$m=\lceil C_0\eps^{-2}\log(2+\eps^2 S)\rceil$. Then $m\ge\eps^{-2}$ for large $C_0$, and
\[
 \log(2+B/m^2)\le 2\log(2+\eps^2S).
\]
Thus Proposition~\ref{iterate} gives the requisite accuracy for sufficiently large $C_0$. Together with the identity map and the exact bound this proves the upper half of Theorem~\ref{mainM}.

\section[Redundant comparisons]{A table with redundant comparisons}\label{table}

We isolate the part of the lower bound that is independent of the graph. Let $K>1$ be fixed. Choose a sufficiently small $a>0$ and a sufficiently small upper bound $\eps_*>0$, both depending only on $K$. For fixed $c>0$ use the parameters
\begin{equation}\label{codeparam}
 0<\eps\le\eps_*,\qquad
 D=\lfloor a\eps^{-2}\log T\rfloor,\qquad
 k=\lfloor cT\eps^{-2}\rfloor .
\end{equation}
We always take $T$ above a sufficiently large constant depending on the fixed choices, uniformly in $\eps$. In particular floors change the displayed quantities by at most a factor of two. A letter will be a vector from a finite alphabet. A probe will be a unit vector used to compare letters by their scalar products.

\begin{lemma}[Separation]\label{sep}
There are an alphabet $\mathcal U$ of unit vectors in $\R^D$ with $|\mathcal U|\ge e^{D/8}$ and a fixed list of unit probes $w_1,\ldots,w_k\in\R^D$ with the following property. For distinct $x,y\in\mathcal U$,
\[
 |\ip{x-y}{w_j}|>K\eps
 \qquad\text{for more than } kT^{-1/2}\text{ indices }j.
\]
\end{lemma}
\begin{proof}
Choose sign strings of length $D$ greedily, removing the strings of Hamming distance less than $D/4$ from each chosen one. A binomial tail estimate \cite{Hoeffding} bounds the number removed at each choice by $2^D e^{-D/8}$. Normalize the resulting sign vectors by $\sqrt D$. Their Euclidean separation is at least one.

For a fixed pair take a standard Gaussian vector $g$ and use $g/\|g\|$ as the probe. In coordinates with first axis along $x-y$, require
\[
 2K\eps\sqrt D+1\le g_1\le 2K\eps\sqrt D+2,\qquad
 \sum_{j>1}g_j^2\le2D .
\]
The second event has probability at least $1/2$ and is independent of the first. For $\eps_*$ small and $D$ large these conditions give $\|g\|\le2\sqrt D$, so the pair is separated. Integrating the Gaussian density over the indicated interval bounds the probability from below by $c_1\exp(-C_1K^2\eps^2 D)$. Choose $a$ small enough that this exceeds $T^{-1/4}$ for all sufficiently large $T$.

For $k$ independent probes the chance of at most $k T^{-1/2}$ successes is at most $\exp(-c_2 kT^{-1/4})$. For example, applying Markov's inequality to the exponential of minus the number of successes gives this estimate directly. The number of pairs is at most $4^D$, whereas $kT^{-1/4}/D$ tends uniformly to infinity with $T$. A union bound finishes the proof.
\end{proof}

For a list $x=(x_1,\dots,x_k)\in\mathcal U^k$ set $C(x)_{ij}=\ip{x_i}{w_j}$. The probes and the alphabet are available to any decoder. A reconstruction is successful if
\begin{equation}\label{tableerror}
 |\widehat C_{ij}-C(x)_{ij}|\le K\eps/3
 \quad\text{except on at most } k^2T^{-1/2}/16\text{ entries}.
\end{equation}

\begin{lemma}[Description length]\label{description}
If a set of reconstructed tables supplies a successful reconstruction for every list, then it has at least $2^{c_* kD}$ members, with an absolute $c_*>0$.
\end{lemma}
\begin{proof}
For any list successfully reconstructed, fewer than $k/4$ rows have at least $kT^{-1/2}/3$ errors. In every other row only one possible letter can have so few discrepancies at the tolerance of \eqref{tableerror}. Otherwise two letters would agree to within $2K\eps/3$ on all but at most $2kT^{-1/2}/3$ positions, contradicting Lemma~\ref{sep}.

For a fixed reconstructed table the set of exceptional rows can be given in $k$ bits, and the letters there have at most $|\mathcal U|^{k/4}$ choices. The table can therefore serve at most $2^k|\mathcal U|^{k/4}$ lists. Divide $|\mathcal U|^k$ by this bound and use $D$ sufficiently large.
\end{proof}

\subsection{Two ways of describing bounded vectors}

Quantization has also been studied for the Johnson--Lindenstrauss lemma by Jacques \cite{Jac} and for fast transforms by Korakitis and Nakos \cite{KN}. Here only the existence of a short description for each particular list enters the lower bound. In the first method we pay for the actual dimension. In the second we pay for the desired accuracy. The distinction will be used for the means of groups of vectors and for deviations from those means.

\begin{lemma}[Rounding]\label{round}
Fix an absolute bound $R_0\ge1$ for vector norms. For a finite list of real vectors in dimension $m$, and $0<\eta\le1$, there are random descriptions using at most $C m\log(C/\eta)$ bits per vector such that, for each pair of distinct labels, the probability of an inner product error greater than $u$ is at most
\[
 4\exp(-c m u^2/\eta^2).
\]
The constants depend only on $R_0$. Repeated vectors at different labels may be rounded separately.
\end{lemma}
\begin{proof}
Independently round each coordinate to the adjacent multiples of $\eta/\sqrt m$ with probabilities giving the original mean. The vector error has norm at most $\eta$. For the number of possible outputs place a disjoint grid cube of side $\eta/\sqrt m$ about each possible rounded point. These cubes are contained in a Euclidean ball of radius $R_0+2$. The unit ball has volume at most $(C/\sqrt m)^m$, as follows by integrating $e^{-m\|x\|^2/2}$ on the ball and on all of $\R^m$. Dividing volumes gives the asserted bit count.

For one pair first take the inner product of the first rounding error with the second original vector, and then of the second rounding error with the rounded first vector. The two sum to the total error. For the first term the sum of squared ranges in Hoeffding's inequality \cite{Hoeffding} is at most $\eta^2 R_0^2/m$. Conditionally on the first rounding the second has the same estimate with $R_0+1$. Use threshold $u/2$ in each bound.
\end{proof}

\begin{lemma}[Projection and rounding]\label{project}
For the same norm bound in any dimension, using $C l$ bits per vector suffices for pairwise inner product errors exceeding $0<u\le1$ with probability at most $C\exp(-c l u^2)$ per pair.
\end{lemma}
\begin{proof}
Apply a shared Gaussian matrix with $l$ rows and independent centered entries of variance $1/l$. For any nonzero vector the ratio of the new squared norm to the old is distributed as $\chi_l^2/l$. For $0<v\le1$,
\[
 \Prob\{|\chi_l^2/l-1|>v\}\le 2e^{-c l v^2}.
\]
Indeed the exponential moment of $\chi_l^2$ at $z<1/2$ is $(1-2z)^{-l/2}$. Using $z=v/8$ and $z=-v/8$ in the exponential tail bounds gives the estimate by the quadratic bound on $-\log(1-2z)-2z$ for $|z|\le1/8$.

Clip projected vectors to the ball of radius $2R_0$. For each pair apply the squared norm estimate to both vectors and their sum and difference, taking $v$ a sufficiently small constant times $u/R_0^2$. Zero vectors among these four are preserved exactly. Except with probability $C e^{-c l u^2}$ no clipping is needed on the pair and polarization bounds its inner product error by $u/2$. Apply Lemma~\ref{round} to the clipped vectors with $\eta=1$. The final error is at most $u$ outside an event of the required probability. The decoder reads only the rounded images and does not need the projection matrix.
\end{proof}

\begin{corollary}[Cost of a bounded-dimensional realization]\label{bitbound}
For \eqref{codeparam} let $m=\lfloor \lambda D\rfloor$ with $\lambda>0$ a fixed small constant. Any $2k$ vectors of bounded norm in this dimension can be described so that each cross inner product has error above $\eps$ with probability at most $T^{-2}$, at total cost at most
\[
 C kD\,\lambda\log(C/(\lambda a)).
\]
The coefficient of $kD$ can be made less than $c_*/4$ by choosing $\lambda$ small after fixing $a$. The threshold on $T$ may then be increased.
\end{corollary}
\begin{proof}
For $T$ large we have $m\ge\lambda a\eps^{-2}\log T/4$. Apply Lemma~\ref{round} with $\eta=c_3\sqrt{\lambda a}$ for a sufficiently small $c_3$.
\end{proof}

In these statements the descriptions are random only to prove existence. Summing the error probabilities bounds the expected number of bad entries. Some fixed outcome works for each list, even though the same vector is used in many pairs. All bit counts can use fixed length slots padded to integer lengths. This avoids needing information about the random choices or about how one description was selected from others.

\section[Paths of copies]{Simulating all pairs at bounded degree}\label{unrestricted}

For an $N$-point list in $\R^d$ let its global cost be the least dimension satisfying \eqref{local} on all pairs. Repetitions are allowed in a list and force equal outputs for those labels. The following version of the nearby-copy argument of \cite{JT} is useful even for lists with repetitions.

\begin{lemma}[Paths of copies]\label{minor}
Suppose $d\ge1$, $N\ge2$ and
\[
 N\left\lceil\frac{N-1}{\Delta-2}\right\rceil\le n.
\]
Then $M^d(n,\Delta,\eps)$ is at least the global cost of every $N$-point list in $\R^d$.
\end{lemma}
\begin{proof}
At each original label partition its other $N-1$ labels into batches of size at most $\Delta-2$. Use one vertex for each batch, connecting these vertices into a path. Each unordered pair of original labels now contributes one edge between the two vertices carrying the relevant batches. There are no parallel edges. The path contributes at most two to the degree at each vertex. All other edges there number at most $\Delta-2$.

Choose the new points distinct and within $\tau>0$ of the originals in $\R^d$, using the availability of infinitely many points in each open ball. Fill any remaining positions with distinct isolated points in the graph. Put $m=M^d(n,\Delta,\eps)$ and realize each such enlarged instance in $\R^m$. Translate one active image to zero. The active graph is connected and has a fixed number of edges with bounded lengths as $\tau\downarrow0$, so all active images are bounded.

Take a convergent subsequence. On the paths each image edge has length at most $2(1+\eps)\tau$, so each path coalesces to a single point. On every comparison the input length converges to the intended distance. Both inequalities in \eqref{local} pass to the limit. This gives a global realization in dimension $m$, including at $\eps=0$.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1.03cm,y=.77cm]
\foreach \i in {1,...,4}{
  \node[text=ink] at (-.36,-\i) {$\i$};
  \draw[sea,very thick] (1,-\i)--(3,-\i);
  \foreach \j in {1,...,3}{\coordinate (p\i\j) at (\j,-\i);}
}
\draw[rust,thick] (p12)--(p22) (p21)--(p32) (p33)--(p41);
\draw[rust,thick] (p11) .. controls (0,-1) and (0,-3) .. (p31);
\draw[rust,thick] (p13) .. controls (5.2,-1) and (5.2,-4) .. (p43);
\draw[rust,thick] (p23) .. controls (4,-2) and (4,-3) .. (p42);
\foreach \i in {1,...,4}{\foreach \j in {1,...,3}{\fill[ink] (p\i\j) circle (2.3pt);}}
\draw[->,ink,thick] (5.1,-2.5)--node[above] {$\tau\to0$}(6.5,-2.5);
\foreach \i/\x/\y in {1/7/-1,2/10/-1,3/7/-4,4/10/-4}{
 \coordinate (q\i) at (\x,\y);
 \ifnum\i<3
  \node[anchor=south,text=ink,inner sep=1pt] at (\x,\y+.12){$\i$};
 \else
  \node[anchor=north,text=ink,inner sep=1pt] at (\x,\y-.12){$\i$};
 \fi
}
\draw[rust,thick] (q1)--(q2)--(q4)--(q3)--cycle (q1)--(q4) (q2)--(q3);
\foreach \i in {1,...,4}{\fill[ink] (q\i) circle(2.3pt);}
\end{tikzpicture}
\caption{Three copies of each of four labels at degree three. The horizontal paths have vanishing lengths. The six other edges retain one distance for each original pair.}
\label{fig:path}
\end{figure}

For $N=\lfloor S/8\rfloor$ and $N\ge2$, the bound in Lemma~\ref{minor} follows from
\[
 N+N^2/(\Delta-2)\le n/8+3n/64<n,
\]
using $S\le n$ and $\Delta/(\Delta-2)\le3$. At degree three a path vertex carries just one comparison. For bounded $S$ one tested edge suffices for the lower estimate up to an absolute factor.

\subsection{Small numbers of effective points}

The origin and $q$ coordinate vectors with $q\le\min\{d,N-1\}$ force dimension at least
\begin{equation}\label{simplex}
 c\frac q{1+q\eps^2}
\end{equation}
for $0\le\eps\le1$. Translate the image of the origin to zero. In the Gram matrix $B$ of the other images the diagonal entries belong to $[1,(1+\eps)^2]$ and the off-diagonal entries have absolute value at most $6\eps$ by polarization. Thus
\[
 \rk B\ge\frac{(\tr B)^2}{\tr(B^2)}
            \ge\frac{q^2}{16q+36q^2\eps^2}.
\]
This is the elementary trace argument underlying the Welch bound \cite{Welch}. Unused list positions can repeat the origin. For $\eps=0$ it already proves the lower estimate. For positive error it gives order at least $\min\{d,S,\eps^{-2}\}$.

\subsection{Large numbers of effective points}

Suppose $\eps\le\eps_*$ and put $A=\eps^2 S$. Choose $K$ sufficiently large for the polarization estimate below, and choose $a$ in Lemma~\ref{sep}. Set
\[
 T=\min\{A,\exp(d\eps^2/a)\}.
\]
If $T$ is bounded by the threshold of the coding lemma, either $S=O(\eps^{-2})$ or $d=O(\eps^{-2})$, and \eqref{simplex} suffices. Otherwise \eqref{codeparam} has $D\le d$ and
\[
 D\asymp\min\{d,\eps^{-2}\log A\}.
\]
Fix $c$ sufficiently small that $2k+1\le N$, which is possible since $T/\eps^2\le S$. Use a list consisting of the origin, $k$ letters, the $k$ fixed probes and repetitions as needed.

Assume every list has a global realization in dimension at most $m=\lfloor\lambda D\rfloor$, padding smaller outputs by zeros. After translation the images of letters and probes have norms at most two. Their squared distances differ from the originals by at most $12\eps$ and their squared norms by at most $3\eps$. Polarization bounds the cross inner product errors by $9\eps$. Apply Corollary~\ref{bitbound} with $\lambda$ fixed small. The expected number of entries with extra error greater than $\eps$ is at most $k^2 T^{-2}$. For $K\ge30$ the reconstruction therefore satisfies \eqref{tableerror} for some choice of the rounded vectors. The number of bits contradicts Lemma~\ref{description}. A list of the required cost exists. Lemma~\ref{minor} transfers it to the prescribed $n$, $\Delta$ and $d$.

Finally, for $\eps_*\le\eps\le1$ the target order is bounded above by a constant times $\min\{d,\log(2+S)\}$. Select $\min\{N,\lceil e^{d/8}\rceil\}$ points of separation one from the normalized sign packing in dimension $d$ used in Lemma~\ref{sep}. The images have separation at least one and diameter at most four. Disjoint open balls of radius $1/2$ around them fit inside a ball of radius $9/2$. This gives the required dimension by volume comparison and completes the proof of Theorem~\ref{mainM}.

\begin{remark}[Lower degrees]
For maximum degree two the exact cost is at most two. Paths can be laid out on lines. In a cycle the longest length is no greater than the sum of the others. A planar chain of lengths $a_1,\ldots,a_s$ has attainable endpoint distances filling the interval from $\max\{0,2\max a_i-\sum a_i\}$ to $\sum a_i$. This follows by adjoining lengths successively and using the triangle inequalities, with all intermediate distances attained by continuity of the endpoint distance on a torus of directions. Removing a longest edge of the cycle puts its length in this interval, so the chain closes. Components can be superimposed. Jain and Tu \cite{JT} give a more general treewidth-two assertion.
\end{remark}

\section[Variational argument]{A variational argument for frames}\label{shrink}

Write $N[v]$ for the vertex $v$ and its neighbors. Let
\[
 B=\max_v\sum_{u\in N[v]} r_u .
\]
In particular $B\le r(\Delta+1)$. We prove the uniform version of \cite[Theorem~3.1]{BD}. The proof also gives a way to realize exact small correlations by choosing a comparison matrix after minimization.

\begin{lemma}[Free directions]\label{free}
Take frames $Y_v$ in dimension $m>B$. Let $Q_v$ project orthogonally onto the complement of the span of the frames $Y_w$ for $w\in N[v]$. Write $k_v=\tr Q_v$. Then
\begin{equation}\label{beta}
 \beta_{uv}=\frac{\tr(Q_uQ_v)}{\sqrt{k_uk_v}}
 \ \in\ [\max\{0,1-B/(m-B)\},1].
\end{equation}
For any auxiliary family of frames $X_v$ of the same widths in a common space, there are finitely many simultaneous frame variations indexed by $j$, starting at the $Y_v$, with
\begin{equation}\label{variation}
 \sum_j\left.\frac{d}{dt}\right|_{0+}
       Y_{u,j}(t)^*Y_{v,j}(t)
      =\beta_{uv}X_u^*X_v-Y_u^*Y_v
\end{equation}
on all edges.
\end{lemma}
\begin{proof}
The numerator in \eqref{beta} equals $\|Q_uQ_v\|_{\HS}^2$ and is at most $\sqrt{k_uk_v}$ by Cauchy--Schwarz. Positivity of $\tr((I-Q_u)(I-Q_v))$ makes the numerator at least $k_u+k_v-m$. Both ranks are at least $m-B$. Dividing the nonnegative numerator by the larger rank gives a lower bound of at least $1-B/(m-B)$.

Let $E_j$ run through the matrix units mapping the auxiliary space into $\F^m$ and put $V_{v,j}=Q_v E_j X_v/\sqrt{k_v}$. Set
\[
 Y_{v,j}(t)=(Y_v+\sqrt t\,V_{v,j})
             (I+t V_{v,j}^*V_{v,j})^{-1/2}.
\]
The range of $V_{v,j}$ is perpendicular to the columns of $Y_v$ and to those of all neighbors. The new columns are orthonormal, and terms of order $\sqrt t$ vanish in every tested product. For one $j$, suppressing that index and writing $N_{uv}=Y_u^*Y_v$, the right derivative is
\[
 V_u^*V_v-\tfrac12 V_u^*V_u N_{uv}
                  -\tfrac12 N_{uv}V_v^*V_v.
\]
The identity $\sum_j E_j^* A E_j=(\tr A)I$ gives $\sum_j V_{u,j}^*V_{v,j}=\beta_{uv}X_u^*X_v$, and for a self product the sum is the identity. This proves \eqref{variation} over both fields.
\end{proof}

\begin{proposition}[Proportional shrinkage, NuShen \cite{BD}]\label{proportional}
For $0<\eps\le1$, dimension $\lceil B(1+1/\eps)\rceil$ suffices for \eqref{prop}.
\end{proposition}
\begin{proof}
Minimize the sum of squared Frobenius norms of the residuals
\[
 R_{uv}=Y_u^*Y_v-\theta_{uv}X_u^*X_v
\]
over frames and allowed coefficients. The feasible product is compact and nonempty. At a minimizer the coefficients $\beta_{uv}$ from Lemma~\ref{free} belong to $[1-\eps,1]$. Moving just the coefficients on the segment toward $\beta_{uv}$ gives
\[
 0\le 2\sum_{uv}\ip{R_{uv}}{(\theta_{uv}-\beta_{uv})X_u^*X_v}.
\]
Holding the coefficients fixed and summing the derivatives of the objective under \eqref{variation} gives
\[
 0\le 2\sum_{uv}\ip{R_{uv}}{\beta_{uv}X_u^*X_v-Y_u^*Y_v}.
\]
All sums count an edge once, in a fixed orientation. Adding gives $0\le-2\sum\|R_{uv}\|_{\HS}^2$. Thus the chosen frames satisfy every proportional constraint.
\end{proof}

Together with \eqref{frameexact} this gives $P_{\F}\lesssim rL$. Since every cross Gram block of isometries has norm at most one, the same upper bound holds for $G_{\F}$.

\subsection{Changing the comparison matrix}

For an assignment of edge lengths $a_{uv}$ in $[1,\Phi]$, put
\[
 z_{uv}=1-\frac{2a_{uv}^2}{1+\Phi^2}.
\]
Then $|z_{uv}|\le\delta$. Minimize $\sum_{uv}(\ip{y_u}{y_v}-z_{uv})^2$ over real unit vectors in dimension $3(\Delta+1)$. By \eqref{beta} we have $\beta_{uv}\ge1/2$. At this minimizer form the matrix with diagonal one, entries $z_{uv}/\beta_{uv}$ on edges and zero on the remaining off-diagonal positions. If $2\Delta\delta\le1$, it is positive semidefinite. Indeed in the quadratic form the absolute contribution of the off-diagonal terms is bounded by the diagonal contribution using $2|s t|\le s^2+t^2$ and the row sums. Write the matrix as the Gram matrix of unit vectors $x_v$.

Apply Lemma~\ref{free} using the $x_v$ as auxiliary columns. The derivative sum on an edge is now $z_{uv}-\ip{y_u}{y_v}$. The total derivative of the loss summed over variations is minus twice the loss, which forces the minimum to vanish. Scaling all $y_v$ by $\sqrt{1+\Phi^2}/2$ gives the prescribed lengths. In the reverse direction a clique on $\Delta+1$ vertices of a tested equilateral set forces dimension at least $\Delta$ by affine independence. This proves the small-spread estimate of Theorem~\ref{mainE}.

\subsection{A bounded-aspect upper bound}

We give the first estimate of \cite[Theorem~9.1]{BD}. Let $D$ be the squared distance matrix, $\mathbf 1$ the all-ones column, $J=\mathbf1\mathbf1^T$ and $\Pi=I-J/n$. Center the original points and append the same coordinate $1/\sqrt{2n}$ to each. The classical double-centering identity for Euclidean distance matrices (see \cite{EDM}) gives the following Gram matrix after the coordinate is appended, as is also seen by expanding all squares.
\[
 B_0=-\tfrac12\Pi D\Pi+\frac{J}{2n}
     =\tfrac12 I-\tfrac12\Pi\big(D-(J-I)\big)\Pi .
\]
Every entry of $D-(J-I)$ lies in $[0,\Phi^2-1]$. Double centering takes the entry, subtracts the row and column means and adds the grand mean. Hence $|(B_0)_{uv}|\le\Phi^2-1$ for $u\ne v$.

Normalize each column vector to unit length, which is possible because of the added coordinate. Apply Proposition~\ref{proportional} and restore the lengths. An edge squared distance changes by at most $2\eta(\Phi^2-1)$ when the proportional error is $\eta$. Use $\eta=1$ for $\Phi=1$ and otherwise $\eta=\min\{1,\eps/(6(\Phi^2-1))\}$. After the common dilation from Section~\ref{rank}, the dimension bound is
\begin{equation}\label{basicPhi}
 M_\Phi\lesssim(\Delta+1)\left(1+\frac{\Phi^2-1}{\eps}\right).
\end{equation}
In particular this gives the $L_\Phi$ upper bound in \eqref{var1} together with Lemma~\ref{extreme}. The other upper bound in that equation follows from Theorem~\ref{mainM}.

\section[Conditional weights]{Conditional weights on incidences}\label{entropy}

We turn to the additive upper bound. In this section and the next we work over the reals. On the pair $uv$ a scalar test $e$ chooses unit coefficient vectors $a_e\in\R^{r_u}$ and $b_e\in\R^{r_v}$. Its target is $c_e=a_e^T X_u^T X_v b_e$. There may be multiple tests on one edge. Let $D$ be an upper bound on the number incident to any vertex, counting multiplicity. We can remove isolated vertices and assume there is at least one test.

\begin{theorem}[Scalar tests]\label{scalar}
Given positive integers $s$ and $m\ge r$, there are frames in dimension $m$ for which every scalar error is at most
\begin{equation}\label{scalarbound}
 C\left(\frac{r+s}{m}
      +\sqrt{\frac{\log(2+D/s)}m}\right).
\end{equation}
\end{theorem}

The objective of introducing $s$ is to remove a factor of order $s$ from the test count in the logarithm. At each step the incidences with high conditional probability can be protected by surrendering $O(s)$ directions. The other incidences are estimated by a truncated entropy. Both the truncation and the protected subspaces depend on a probability distribution that is chosen only at the end.

\subsection{Tilting a finite product space}

Fix the input dimension $d$ of the frames and let $\mathcal H$ consist of the $2md$ signed real matrix units of size $m$ by $d$ multiplied by $\sqrt{md}$. Under the uniform measure $U$ a letter $H$ has mean zero and
\begin{equation}\label{cov}
 \E_U H_{ij}H_{kl}=\mathbf1_{\{i=k,\ j=l\}} .
\end{equation}
Use $N$ independent letters and the product law $U^N$. Let $w_e$ be strictly positive functions of the whole word, with $\sum_e w_e=1$ pointwise, and $p_v=\sum_{e\ni v}w_e$. Write $\pi_e=\E w_e$ and $\pi_v=\E p_v$. Thus $\sum_v\pi_v=2$.

For a prefix $\omega$ use $w_e(\omega)$ and $p_v(\omega)$ for the conditional expectations given that prefix under the uniform product law. Under the law tilted by the terminal density $w_e/\pi_e$, the distribution of the next letter given $\omega$ is
\[
 P_e(H)=U(H)\frac{w_e(\omega H)}{w_e(\omega)} .
\]
Use the same convention for $P_v$ with $p_v$ and denote expectations over the corresponding whole words by $\E_e,\E_v$. In particular for any function $Z$ of the word,
\begin{equation}\label{mixture}
 \sum_{e\ni v}\pi_e\E_e Z=\pi_v\E_v Z .
\end{equation}
This identity requires the same $Z$ at each incident test. For quantities involving the test index, we will instead use $z_e(\omega)=w_e(\omega)/p_v(\omega)$ at a specified vertex $v$. On this prefix $z_e$ is the conditional probability of the test given the vertex.

Let $\KL(P\|Q)=\sum_H P(H)\log(P(H)/Q(H))$. A step is regular at the incidence $(v,e)$ if both densities $P_e/U$ and $P_v/U$ lie pointwise in $[3/4,5/4]$. This is a condition on the prefix, before the letter is drawn. Call the incidence light at the step when $z_e\le1/s$ and heavy otherwise.

Throughout the proof $C_*$ or $O_*(1)$ may depend on the graph, the fixed dimensions, the test family and $s$. Such constants are independent of $N$ and of the positive functions $w_e$. The unsubscripted $C$ is absolute.

\begin{lemma}[Entropy accounting]\label{truncated}
The weighted expected number of irregular steps, summed over incidences, is $O_*(1)$. On light regular incidences we have
\begin{equation}\label{lightKL}
 \sum_v\sum_{e\ni v}\pi_e\E_e
 \sum_{\substack{\text{light, regular}\\\text{steps at }(v,e)}}
       \KL(P_e\|P_v)
 \le C\log(2+D/s).
\end{equation}
\end{lemma}
\begin{proof}
Multiplying successive conditional likelihood ratios and taking logarithms gives
\begin{equation}\label{chain}
 \pi_e\E_e\sum_{j=1}^N\KL(P_e\|U)
 =\E_{U^N} w_e\log(w_e/\pi_e)\le \pi_e\log(1/\pi_e).
\end{equation}
Here and below step laws in sums are evaluated at the corresponding prefixes. The last bound uses $w_e\le1$. The analogous identity holds with $p_v$ and $\pi_v$. By \eqref{mixture} these estimates bound the weighted sum over all incidences and steps of both divergences to $U$ by $O_*(1)$. On our fixed finite alphabet the complement of the indicated density range has divergence from $U$ bounded below by a positive constant, by compactness and strict convexity. This proves the first assertion.

For the sharper assertion fix $v$ and work under its tilted law. The next value of $z=z_e$ is $z'=zP_e(H)/P_v(H)$. This is a martingale update. Put $q=\min\{1,2/s\}$ and let
\[
 \phi(x)=
 \begin{cases}
 x\log x,&0\le x\le q,\\
 (1+\log q)x-q,&q\le x\le1,
 \end{cases}
 \qquad \phi(0)=0 .
\]
Convexity gives nonnegative conditional expected increments of $\phi$. On light regular incidences, $z,z'\le q$, since the ratio of the densities is at most $5/3$ and all probabilities are at most one. Therefore
\[
 \E_{P_v}[\phi(z')-\phi(z)]=z\,\KL(P_e\|P_v).
\]
For each prefix $\sum_{e\ni v}z_e=1$. Consequently the final sum of potentials is at most $\phi(1)$ by convexity along $[0,1]$. Padding with zeros to $D$ terms gives an initial sum at least $D\phi(1/D)$ by Jensen's inequality. Their difference is at most
\[
 \phi(1)-D\phi(1/D)=
 \begin{cases}
 \log(qD)+1-q,&qD\ge1,\\
 (D-1)q,&qD<1.
 \end{cases}
\]
Both are $O(\log(2+D/s))$. For a function $Z$ of the current prefix, $\pi_v\E_v[z_e Z]=\pi_e\E_e Z$ by the prefix densities. Sum the nonnegative increments and use this identity on the light regular ones. Summing with weights $\pi_v$ proves \eqref{lightKL}.
\end{proof}

\subsection{Conditional means}

Let $B_e=\E_{P_e}H$ and $B_v=\E_{P_v}H$. On every regular step at $(v,e)$,
\begin{equation}\label{bessel}
 \|B_e-B_v\|_{\HS}^2\le C\KL(P_e\|P_v).
\end{equation}
Indeed \eqref{cov} makes the entries of $H$ orthonormal functions in $L^2(U)$. The left side is bounded by the squared $L^2(U)$ distance between the densities by Bessel's inequality. On the regular interval the second derivative of $x\log x$ is bounded below by $4/5$. Taylor's inequality, integrated against $U$, gives \eqref{bessel}.

We need a bound without any lightness or regularity restriction as well. Put $\TV(P,U)=\frac12\sum_H|P(H)-U(H)|$. On the fixed alphabet, $\TV(P,U)^2\le C_*\KL(P\|U)$ by the same second derivative argument on $[0,|\mathcal H|]$, using continuity at zero and Cauchy--Schwarz. The conditional means have norm at most $2\sqrt{md}$ times the corresponding total variation distance. Thus \eqref{chain} and \eqref{mixture} give
\begin{equation}\label{rough}
 \sum_v\sum_{e\ni v}\pi_e\E_e\sum_{j=1}^N
 \left(\|B_e-B_v\|_{\HS}^2+
 \TV(P_e,U)^2+\TV(P_v,U)^2\right)\le C_* .
\end{equation}
The constants in \eqref{rough} will only occur in errors vanishing as $N$ tends to infinity.

\section{Motion of orthonormal frames}\label{motion}

Fix $T>0$, $N>T$, and $h=T/N$. Use the weights of Section~\ref{entropy} without any restrictions except positivity and pointwise normalization. Start with any frames $Y_v$ of the required widths in $\R^m$. At each step use the current frames and the conditional weights of the prefix already drawn. For an incidence at $v$ let $y_e$ denote the projection of the \emph{opposite} test vector in the current output onto the complement of the columns of $Y_v$. Thus if the test is $a^TY_u^TY_v b$ then $y_e=P Y_u a$, with $P=I-Y_vY_v^T$. Use
\begin{equation}\label{protect}
 Q_v=P\left(I+N\sum_{e\ni v}(s z_e-1/2)_+\,y_e y_e^T\right)^{-1}P.
\end{equation}
Here $t_+=\max(t,0)$. The inverse makes this a continuous choice even at a change in linear dependence between test directions.

We have $0\preceq Q_v\preceq I$, $Q_vY_v=0$ and
\begin{equation}\label{rankloss}
 \rk(I-Q_v)\le r+2s.
\end{equation}
Indeed fewer than $2s$ incidences have $z_e>1/(2s)$. On a heavy incidence the matrix inside the inverse is at least $I+(N/2)y_e y_e^T$. Inverse order and $Q_v^2\preceq Q_v$ give
\begin{equation}\label{heavy}
 \|Q_vY_u a\|^2\le
 \frac{\|y_e\|^2}{1+(N/2)\|y_e\|^2}\le2/N.
\end{equation}
This is the estimate that allows us to omit heavy incidences from \eqref{lightKL}.

With the next common letter $H$, set
\[
 V_v=m^{-1/2}Q_v(H-B_v)X_v,\qquad
 Y'_v=(Y_v+\sqrt h V_v)(I+hV_v^TV_v)^{-1/2}.
\]
These are again frames because $Y_v^T V_v=0$. Each $V_v$ has norm bounded by $C_*$ uniformly in the prefix, the weights and $N$. For one test write
\[
 C_e=a^TY_u^TY_v b,\qquad c_e=a^TX_u^TX_v b .
\]
Expanding the inverse square roots by spectral calculus gives
\begin{align}
 C'_e&= C_e+\sqrt h A_e+h J_e+O_*(h^{3/2}),\label{taylor}\\
 A_e&=a^T(V_u^TY_v+Y_u^TV_v)b,\notag\\
 J_e&=a^T\big(V_u^TV_v-\tfrac12 V_u^TV_uY_u^TY_v
                   -\tfrac12 Y_u^TY_v V_v^TV_v\big)b .\notag
\end{align}
The uniform remainder is justified for all sufficiently large $N$ with $T$ fixed. Below, step $j$ has deterministic weight $d_j=(1-h)^{N-j}$, so
\begin{equation}\label{decay}
 \sum_{j=1}^N h d_j\le1,\qquad \sum_{j=1}^N h d_j^2\le1 .
\end{equation}

\subsection{The first-order term}

We will estimate the average under $\pi_e\E_e$ of the absolute value of $\sum_j \sqrt h\,d_j A_e$. The conditional expectation throughout this calculation is under the edge law $P_e$. The conditional mean of the part of $A_e$ involving $V_v$ equals
\[
 m^{-1/2}(Q_vY_u a)^T(B_e-B_v)X_v b.
\]
On light regular steps, sum its absolute value times $\sqrt h\,d_j$ using Cauchy--Schwarz over steps, incidences and prefixes. The first squared factor, coming from $\sqrt h\,d_j$, sums to at most two by \eqref{decay}. The second factor is bounded using \eqref{bessel} and \eqref{lightKL}. The contribution is
\[
 O\left(\sqrt{\frac{\log(2+D/s)}m}\right).
\]
On irregular steps all quantities before the factor $\sqrt h\,d_j$ are bounded by $C_*$ and their total expected count is at most $C_*$ by Lemma~\ref{truncated}. This costs $O_*(\sqrt h)$. On the other heavy steps use \eqref{heavy} and Cauchy--Schwarz with \eqref{rough} to get $O_*(N^{-1/2})$. The incidence sum includes both endpoints.

Subtract these conditional means from $A_e$. For each $e$ this gives martingale differences with respect to its tilted law. When both incidences are regular, the variable part of $A_e$ is the Frobenius pairing of $H$ with a matrix of Frobenius norm at most $2/\sqrt m$. Its variance is at most its second moment after dropping the constant term. The density bound $P_e/U\le5/4$ and \eqref{cov} make that moment at most $5/m$. At any other step the variance is $O_*(1)$. Orthogonality of martingale differences at different times and \eqref{decay} show that the weighted mean square of the centered sum is at most
\[
 5/m+O_*(h).
\]
Taking the square root bounds the mean absolute value.

\subsection{The second-order term}

First compute the conditional mean of $J_e$ under $U$ with both centering matrices $B_u,B_v$ set to zero. The matrices $Q_i$ remain fixed at the current prefix. By \eqref{cov}, the mean of $V_u^TV_v$ in this calculation equals
\[
 \frac{\tr(Q_uQ_v)}m X_u^T X_v ,
\]
and the self products have means $I\tr(Q_i^2)/m$. All three multipliers lie in $[1-2(r+2s)/m,1]$. For instance, for positive contractions $Q,R$,
\[
 m-\tr(QR)=\tr(I-Q)+\tr(Q(I-R))
       \le \rk(I-Q)+\rk(I-R).
\]
Consequently the reference drift equals $c_e-C_e+O((r+s)/m)$ with an absolute constant.

Restoring $P_e,B_u,B_v$ changes this conditional mean in absolute value by at most
\[
 C_*\big(\TV(P_e,U)+\TV(P_u,U)+\TV(P_v,U)\big).
\]
To see this, changing the law on a bounded function costs at most twice its uniform norm times total variation. Each change of a centering matrix enters a polynomial of degree at most two on a fixed bounded set, and $\|B_i\|_{\HS}\le2\sqrt{md}\,\TV(P_i,U)$. The weighted sum of the expected squares of these errors over all times is $O_*(1)$ by \eqref{rough}. Since $\sum h^2d_j^2\le h$, their integrated contribution in mean absolute value is $O_*(\sqrt h)$. The centered fluctuations of $J_e$ contribute $O_*(\sqrt h)$ by martingale orthogonality, using the uniform bound on $J_e$.

\subsection{Choosing the weights}

After subtracting $c_e$ in \eqref{taylor}, the reference drift gives multiplier $1-h$ on $C_e-c_e$. Iterate this recursion. The initial error is at most two and the remainder terms contribute $O_*(\sqrt h)$ by \eqref{decay}. The preceding estimates give
\begin{align}
 \sum_e\pi_e\E_e |C_e^{\rm end}-c_e|
 &\le 2e^{-T}
   + C\left(\frac{r+s}{m}
     +\sqrt{\frac{\log(2+D/s)}m}\right)+o_*(1)
 \label{integrated}
\end{align}
as $N\to\infty$ at fixed $T$. The error term tends to zero uniformly over the weights, even those for which some $\pi_e$ are very small. The chain rule was applied before averaging, with the factor $\pi_e$ retained.

For each fixed $N$ let $q$ be the number of tests. On each terminal word restrict the weight vector to the simplex with all coordinates at least $e^{-2N}/q$. On this product of compact convex sets, calculate the above process for all words from any family of weights. Write $f_e=|C_e^{\rm end}-c_e|$ for the resulting terminal absolute errors, and replace the weights on each word by
\[
 \widetilde w_e=\frac{\exp(Nf_e)}{\sum_{i}\exp(Nf_i)} .
\]
Since $0\le f_e\le2$, these weights are in the same truncated simplex. All conditional denominators are positive. Formula \eqref{protect} and the positive inverse square roots vary continuously. Brouwer's fixed point theorem gives a family with $\widetilde w_e=w_e$.

At this fixed point the identity for the logarithm of the exponential sum gives, on each word,
\[
 \max_e f_e\le \sum_e w_e f_e +\frac{\log q}{N}.
\]
The expectation of the sum on the right under $U^N$ is exactly the left side of \eqref{integrated}. Hence there is a word achieving the bound there on its maximum error, with the additional term $(\log q)/N$. The minimum possible maximum error exists on the compact product of frame spaces. Bound this minimum first by letting $N\to\infty$ at fixed $T$, then $T\to\infty$. This proves Theorem~\ref{scalar}.

\section{From scalar tests to blocks}\label{addUpper}

A unit sphere in real dimension $l$ admits a $1/4$-net of size at most $9^l$. Indeed a maximal separated set has disjoint open balls of radius $1/8$ inside the ball of radius $9/8$ about the origin. If $B$ is rectangular then a net on each coefficient sphere bounds
\[
 \|B\|_{\op}\le2\max_{a,b}|a^TBb|.
\]
Approximating the maximizing pair costs at most $(1/4+1/4)\|B\|_{\op}$ by changing its arguments successively. For a symmetric matrix the corresponding quadratic bound needs only one net, by the same expansion on a maximizing unit vector.

For real frames test every pair in these two coefficient nets on each edge. We have $D\le\Delta 9^{2r}$. Take $s=\lceil1/\eps\rceil$ in Theorem~\ref{scalar}. Then $\log(2+D/s)\lesssim r+\log(2+\eps\Delta)$ and the choice
\begin{equation}\label{degreebound}
 m=\left\lceil C\eps^{-2}\big(r+\log(2+\eps\Delta)\big)\right\rceil
\end{equation}
makes the scalar errors at most $\eps/2$ for large enough $C$. Here $(r+s)/m\lesssim \eps/C$, so both terms of \eqref{scalarbound} are controlled. The doubled estimate gives \eqref{additive}.

There is another bound when the graph has few tests in total. We use a common linear map on a finite union of subspaces. For the broader theory of embedding unions of subspaces by subgaussian matrices see Dirksen \cite{Dir}. Here we use the rank-halving estimate to refine the dependence on the number of subspaces. For each edge take a $1/4$-net on the sphere in the joint input span of the two frames, of real dimension at most $2r$. Use Proposition~\ref{iterate} on all these nets with
\[
 B\le S^2 9^{2r},\qquad
 m=\left\lceil C\eps^{-2}\big(r+\log(2+\eps^2 S)\big)\right\rceil.
\]
Since $\log(2+B/m^2)\le2r\log 9+2\log(2+\eps^2 S)$, a sufficiently large $C$ makes the quadratic error on each joint span at most $\tau$, an arbitrarily small absolute multiple of $\eps$. This uses the symmetric net bound just proved for the compression of the error operator to that span.

Write $Z_v$ for the image of $X_v$ under the resulting linear map. For each nonisolated $v$,
\[
 \|Z_v^T Z_v-I\|_{\op}\le\tau,\qquad
 \|Z_u^TZ_v-X_u^TX_v\|_{\op}\le\tau
 \quad(uv\in E(H)).
\]
The second estimate follows by taking the bilinear form of the compressed error on the joint span. Replace $Z_v$ by its polar frame $Y_v=Z_v(Z_v^TZ_v)^{-1/2}$. Every singular value of $Z_v$ lies in $[\sqrt{1-\tau},\sqrt{1+\tau}]$, so $\|Y_v-Z_v\|_{\op}\le\tau$ for $\tau\le1/2$. Changing the two factors successively adds at most $3\tau$ to the cross error. Choose $\tau\le\eps/4$ and supply arbitrary frames at isolates.

For complex inputs regard $\C^{r_v}$ as a real coefficient space of dimension $2r_v$ and take the real part of the inner product. The real result gives real isometries $Y_v$ with the desired error for all such pairings, replacing $r$ by $2r$ in the estimate. Define complex-linear maps into $\C^m$ by
\[
 \widetilde Y_v z=
   \big(Y_v z-\mathrm i Y_v(\mathrm i z)\big)/\sqrt2 .
\]
Their squared norms equal $\|z\|^2$. The real part of any cross inner product is the average of the real pairings on $(z,w)$ and $(\mathrm iz,\mathrm iw)$, with the same input target. Varying the phase of one argument bounds the absolute complex error on unit vectors. This proves \eqref{additive} in the complex case as well.

Taking the smaller logarithm and using
\[
 \min\{\eps\Delta,\eps^2 S\}=\eps^2L
\]
gives the second bound in \eqref{fformula}. The first follows from proportional shrinkage and exact completion. This finishes the upper bound in Theorem~\ref{mainG}.

\section{Copy graphs and fourth moments}\label{moment}

For a real or complex matrix $D$ use the Schatten norm
$\|D\|_4^4=\tr((D^*D)^2)$. Thus $\|D\|_4^2=\|D^*D\|_{\HS}=\|DD^*\|_{\HS}$. We will apply Poincar\'e inequalities to matrices made of many columns. The fourth moment is needed because knowing the sum of squared displacement lengths alone gives poor control on the interaction between errors in different columns.

\begin{lemma}[Internal graphs, NuShen \cite{BD}]\label{exp}
For each integer $h\ge1$ there is a simple graph $T_h$ on $h$ vertices with maximum degree at most $20$. Every set of at most $h/2$ vertices has at least one tenth its size in external neighbors. For real or complex matrices $D_j$ of the same shape and mean $\overline D$, counting each edge once,
\begin{equation}\label{poincare}
 \sum_j\|D_j-\overline D\|_{\HS}^2
   \le4000\sum_{j\ell\in T_h}\|D_j-D_\ell\|_{\HS}^2 .
\end{equation}
\end{lemma}
\begin{proof}
For $h=1$ both statements hold. Otherwise take ten independent uniform permutations and join each vertex to its images, omitting loops and merging parallel edges. Each vertex has at most twenty image or preimage neighbors. If a set of size $b\le h/2$ has fewer than $b/10$ external neighbors, some set of size $t=\lfloor b/10\rfloor$ contains them all. All ten permutations must send the original set into the union of these two sets. Put $C=\binom hb$ and $B=\binom{b+t}b$. The number of choices for the two sets is at most $C^2$, so the failure probability at size $b$ is at most
\[
 C^2(B/C)^{10}=B^2(B/C)^8
       \le \big(8(3/5)^8\big)^b\le4^{-b}.
\]
Here $B^2\le2^{2(b+t)}\le8^b$ and each factor in the product for $B/C$ is at most $(b+t)/h\le3/5$. Summing over $b\ge1$ gives a probability less than one.

For a nonnegative scalar $g$ supported on at most half the vertices, integrate the edge boundary estimate over superlevel sets of $g^2$. It gives
\[
 \tfrac1{10}\sum_j g_j^2
 \le \sum_{j\ell\in T_h}|g_j^2-g_\ell^2|
 \le \left(\sum_{j\ell\in T_h}(g_j-g_\ell)^2\right)^{1/2}
        \left(40\sum_jg_j^2\right)^{1/2}.
\]
For a real function subtract a median and apply this estimate separately to its positive and negative parts. The sum of the two edge energies is at most the energy of the function, and the mean minimizes the sum of squared deviations. The scalar inequality follows. Apply it to each real and imaginary entry and sum to obtain \eqref{poincare}.
\end{proof}

For background on nonlinear spectral gaps and their comparison across target spaces see Mendel and Naor \cite{MN} and Naor \cite{Naor}. For the Schatten fourth power the following direct argument uses only the scalar inequality and matrix multiplication.

\begin{lemma}[Fourth moments]\label{fourth}
For the graphs of Lemma~\ref{exp},
\begin{equation}\label{fourineq}
 \sum_j\|D_j-\overline D\|_4^4
      \lesssim\sum_{j\ell\in T_h}\|D_j-D_\ell\|_4^4 .
\end{equation}
The constant does not depend on either matrix dimension.
\end{lemma}
\begin{proof}
Write $E_j=D_j-\overline D$, $A_j=E_j^*E_j$ and
\[
 V=\sum_j\|A_j\|_{\HS}^2,\qquad
 W=\sum_{j\ell\in T_h}\|E_j-E_\ell\|_4^4 .
\]
Apply \eqref{poincare} to $E_jx$ for each $x$ to get
\[
 0\preceq\sum_j A_j\preceq
 4000\sum_{j\ell\in T_h}(E_j-E_\ell)^*(E_j-E_\ell).
\]
The Frobenius norm is monotone on positive matrices, since for $0\preceq A\preceq B$ we have $\tr(B^2-A^2)=\tr((B-A)(B+A))\ge0$. By Cauchy--Schwarz and $|E(T_h)|\le10h$ this gives $h\|\overline A\|_{\HS}^2\lesssim W$.

For compatible matrices $\|U^*V'\|_{\HS}\le\|U\|_4\|V'\|_4$ by applying trace Cauchy--Schwarz to $UU^*$ and $V'V'^*$. Expand $A_j-A_\ell$ into two products to get
\[
 \|A_j-A_\ell\|_{\HS}
   \le(\|E_j\|_4+\|E_\ell\|_4)\|E_j-E_\ell\|_4 .
\]
Apply \eqref{poincare} to the $A_j$. Cauchy--Schwarz on edges and the degree bound give
\[
 V=h\|\overline A\|_{\HS}^2+\sum_j\|A_j-\overline A\|_{\HS}^2
          \lesssim W+\sqrt{VW}.
\]
Absorbing the last term proves \eqref{fourineq}.
\end{proof}

\subsection{Converting local estimates to rank}

Call a group of columns used together at one position a port. The next lemma separates the graph construction producing these columns from the common rank argument. It allows the norm and overlap errors to have different sizes.

\begin{lemma}[Means of ports]\label{means}
Take $k\ge2$, $R\ge1$ and matrices $F_{ij}$ of size $m$ by $R$ for $1\le i,j\le k$, $i\ne j$. For fixed $i$, the $k-1$ indices $j\ne i$ carry the graph $T_{k-1}$. Suppose that for nonnegative $\alpha,\sigma$ and $\alpha$ sufficiently small,
\begin{align}
 \|F_{ij}\|_{\HS}^2 &=R,\label{localF}\\
 \|F_{ij}^*F_{ij}-I\|_{\HS}^2,\quad
 \|F_{ij}^*F_{ji}\|_{\HS}^2 &\le R\sigma,\notag\\
 \|F_{ij}-F_{i\ell}\|_{\HS}^2 &\le R\alpha,\notag\\
 \|F_{ij}-F_{i\ell}\|_4^4 &\le R(\alpha^2+\sigma)
                  \qquad(j\ell\in T_{k-1}).\notag
\end{align}
The third line also applies only on edges of $T_{k-1}$. Then
\begin{equation}\label{rankports}
 m\gtrsim \frac{kR}{1+k(\alpha+\sigma)} .
\end{equation}
\end{lemma}
\begin{proof}
Put $Q_i=(k-1)^{-1}\sum_{j\ne i}F_{ij}$ and $E_{ij}=F_{ij}-Q_i$. Lemmas~\ref{exp} and~\ref{fourth} imply
\begin{equation}\label{porterror}
 \sum_{j\ne i}\|E_{ij}\|_{\HS}^2\lesssim kR\alpha,\qquad
 \sum_{j\ne i}\|E_{ij}\|_4^4\lesssim kR(\alpha^2+\sigma).
\end{equation}
By the variance identity $\|Q_i\|_{\HS}^2\ge R/2$ for small $\alpha$. Also $\|F_{ij}\|_4^4=R+\|F_{ij}^*F_{ij}-I\|_{\HS}^2$. Thus $\|Q_i\|_4^4\le R(1+\sigma)$ by convexity. Equivalently, $Q_i^*Q_i$ is dominated by the mean of the $F_{ij}^*F_{ij}$, to which one can apply convexity of the squared Frobenius norm.

To control cross terms, let $\Pi$ be the range projection of $F=F_{ji}$. Then $\|FF^*-\Pi\|_{\HS}^2\le R\sigma$ by comparing the nonzero squared singular values with one. The kernel contributes only on the input side of the inequality. Hence
\begin{align}
 \|E^*F\|_{\HS}^2
 &\le\|E\|_{\HS}^2+\|E\|_4^2\sqrt{R\sigma}\notag\\
 &\le\|E\|_{\HS}^2+\tfrac12(\|E\|_4^4+R\sigma).\label{mixed}
\end{align}
For two errors use $\|E^*E'\|_{\HS}^2\le(\|E\|_4^4+\|E'\|_4^4)/2$. Expand
\[
 Q_i^*Q_j=(F_{ij}-E_{ij})^*(F_{ji}-E_{ji}).
\]
Bound the squared norm by four times the sum of the four squared norms. The pure frame term is at most $R\sigma$ and \eqref{mixed} treats either single error. Now \eqref{porterror} yields
\[
 \sum_{i\ne j}\|Q_i^*Q_j\|_{\HS}^2\lesssim k^2R(\alpha+\sigma).
\]
Finally $B=\sum_i Q_iQ_i^*$ has trace at least $kR/2$ and
\[
 \tr(B^2)=\sum_{i,j}\|Q_i^*Q_j\|_{\HS}^2
        \lesssim kR\big(1+k(\alpha+\sigma)\big).
\]
Use $m\ge\rk B\ge(\tr B)^2/\tr(B^2)$.
\end{proof}

The estimate \eqref{mixed} uses the range projection to keep the first term independent of $R$. Replacing $F$ by its Frobenius norm in that step would multiply the displacement cost by $R$.

\section{Two lower bounds for frames}\label{flower}

\subsection{The contribution of the widths}

First suppose $\Delta\ge21$. Put $p=\lfloor(\Delta+1)/22\rfloor$ and choose the largest $k$ with $k(k-1)p\le n$. Then $k\ge2$, $p\asymp\Delta$, and $kp\asymp S$. For each pair $(i,a)$ with $i\in[k]$, $a\in[p]$ fix a width-$r$ coordinate frame with all these $kp$ frames mutually orthogonal. Here $[k]=\{1,\ldots,k\}$. Port $ij$, $j\ne i$, consists of $p$ vertices carrying the $p$ frames with index $i$. The comparisons are as follows.
\begin{enumerate}
\item Test all pairs within each port.
\item Test every pair across opposite ports $ij$ and $ji$.
\item For fixed $i$ connect its ports by $T_{k-1}$. Across every such connection test all $p^2$ pairs.
\end{enumerate}
The number of neighbors of any vertex is at most $p-1+p+20p=22p-1$. Additional isolated vertices fill the unused positions. The only input blocks are zeros and identities. In the third group the array of targets is $I_{pr}$.

Let $\varepsilon_I$ and $\varepsilon_Z$ be upper bounds on the operator errors on identities and zeros respectively. In the additive case both equal $\eps$, and in the proportional case they are $\eps$ and zero. Write $R=pr$ and concatenate the output frames of a port into $F_{ij}$. Then \eqref{localF} holds, and
\[
 \|F_{ij}^*F_{ij}-I\|_{\HS}^2,\quad
 \|F_{ij}^*F_{ji}\|_{\HS}^2\le Rp\varepsilon_Z^2.
\]
Indeed each tested zero block has squared Frobenius norm at most $r\varepsilon_Z^2$. For a connection of the third kind put $D=F_{ij}-F_{i\ell}$. The diagonal blocks of $D^*D$ have operator norm at most $2\varepsilon_I$ by expanding the difference of two isometries with cross product near $I$. Each off-diagonal block is a sum of four terms of operator norm at most $\varepsilon_Z$. Thus
\[
 \|D\|_{\HS}^2\le2R\varepsilon_I,\qquad
 \|D\|_4^4\le 4R\varepsilon_I^2+16Rp\varepsilon_Z^2 .
\]
Lemma~\ref{means} with $\alpha=2\varepsilon_I$ and $\sigma=16p\varepsilon_Z^2$ proves
\[
 m\gtrsim\frac{kpr}{1+k(\varepsilon_I+p\varepsilon_Z^2)}
\]
for sufficiently small $\eps$, including zero. Since $p\asymp\Delta$, this implies
\begin{equation}\label{baseG}
 P_{\F}\gtrsim rL,\qquad
 G_{\F}\gtrsim r\min\{L,\eps^{-2}\}
\end{equation}
with $\eps^{-2}=+\infty$ at zero.

\subsection{Reducing the degree to three}

Use $p=1$ in the construction, initially allowing degree $21$. Split each vertex into a cycle of $21$ copies of its frame. Test the identity along each cycle edge. Assign each former incident edge to a different cycle vertex, so the final degree is at most three. Use the largest $k$ with $21k(k-1)\le n$. For $n<42$ one frame suffices for a constant-factor lower bound since $S$ is bounded in the degree range under discussion.

An identity test between isometries $U,V$ implies
\[
 \|U-V\|_{\op}^2=\|2I-U^*V-V^*U\|_{\op}\le2\eps.
\]
At each cycle let $F_{ij}$ be the frame at the vertex used for its comparison to the opposite port. On a connection in $T_{k-1}$ these chosen frames are at most $21$ identity edges apart, counting up to ten cycle edges at either end. Their squared operator distance is $O(\eps)$. Hence their squared Frobenius distance is $O(r\eps)$ and the fourth power of their Schatten norm of difference is $O(r\eps^2)$. Opposite overlaps have squared Frobenius norm at most $r\eps^2$. Apply Lemma~\ref{means} with $R=r$, $\alpha=C\eps$ and $\sigma=C\eps^2$. This gives $m\gtrsim kr/(1+k\eps)$ for small $\eps$. Since $3\le\Delta<21$ and $k\asymp\sqrt n$, this proves \eqref{baseG} also in this range.

For $\eps$ above the fixed small threshold, a clique of $\Delta+1$ mutually orthogonal width-$r$ frames forces output dimension at least $(\Delta+1)r$ in the proportional problem. In the additive problem one frame forces $r$. These bounds extend \eqref{baseG} to $0\le\eps\le1$. They finish the proportional estimate.

\subsection{The logarithm for narrow frames}

Put $t=\eps^2 L=\min\{\eps^2 S,\eps\Delta\}$. For bounded $t$ the additive estimate \eqref{baseG} already matches the required upper bound up to constants. For $t$ larger than a sufficiently large absolute constant and $\eps$ sufficiently small it remains to prove
\begin{equation}\label{loglower}
 G_{\F}\gtrsim\eps^{-2}\log t.
\end{equation}
Indeed then \eqref{baseG} gives the term $r\eps^{-2}$. We may take width one. Real inputs also suffice in the complex case because taking real parts of inner products turns an output in $\C^m$ into one in $\R^{2m}$ at the same absolute tolerance.

Use the table of Section~\ref{table} with $T=t$ and $K\ge30$. Choose $a$ first, then $c>0$ sufficiently small as specified below. For each list make one center vertex for each letter $x_i$ and each probe $w_j$. If $k\le\Delta$ simply test the complete bipartite graph on the two lists. If $k>\Delta$, put
\[
 h=\left\lceil\frac{k}{\Delta-1}\right\rceil
\]
and partition each list into $h$ groups of size at most $\Delta-1$. Give each center $h$ leaves with the same input vector and test the center against all its leaves. For a letter and a probe test the two leaves indexed by the group of the opposite label. Thus each leaf participates in at most $\Delta-1$ cross comparisons.

The parameters satisfy $k\le cS$ and $k\le c\Delta/\eps$. In the leaf case $h\le3k/\Delta\le3c/\eps\le\Delta$, where the last inequality uses $t\le\eps\Delta$ and $t$ large. Also $2k(1+h)\le2cn+6c^2 n\le n$. In the other case $2k\le2cn$. Add isolates to get exactly $n$ vertices in either case.

Suppose all lists have such outputs in real dimension $m=\lfloor\lambda D\rfloor$. Use $A_i,B_j$ for the center vectors and write a comparison as a pair $A_i+E,B_j+F$. The leaf identity tests give
\[
 \|E\|,\|F\|\le\sqrt{2\eps}.
\]
When there are no leaves take $E=F=0$. The quantity
\begin{equation}\label{truncatedpair}
 \ip{A_i}{B_j}+\ip{E}{B_j}+\ip{A_i}{F}
\end{equation}
recovers the target within $3\eps$ because the discarded term has absolute value at most $2\eps$.

Use Corollary~\ref{bitbound} on the centers at cost at most $c_* kD/4$. When there are leaves, separately describe all centers and all displacements normalized by $\sqrt{2\eps}$ using Lemma~\ref{project} with $l=\lceil C\eps^{-1}\log t\rceil$ and tolerance $\sqrt{\eps/2}$. After rescaling, each mixed term has error at most $\eps$ except with probability at most $t^{-2}$ for sufficiently large $C$. The additional cost is
\[
 O(kh\eps^{-1}\log t)=O(kc\eps^{-2}\log t)
\]
since $h\le3c/\eps$. The constant in this bound is independent of $c$. Choose $c$ small enough after fixing $a$ to make this cost at most $c_* kD/4$.

The graph and the ordering of all descriptions are fixed independently of the list. By expectation there is a description with at most $3k^2 t^{-2}$ failed entries. Elsewhere the total error is at most $6\eps$. This meets \eqref{tableerror} for large $t$ and contradicts Lemma~\ref{description}. The dimension must satisfy \eqref{loglower}.

For the remaining fixed range $\eps_*\le\eps\le1/2$ use scalar orthogonal inputs on a clique of size $\Delta+1$. The real parts of the output inner products are at most $1/2$ on distinct pairs. Unit vectors so separated force $m\gtrsim\log(2+\Delta)$ by packing balls of radius $1/2$, realifying if needed. Together with the bound $r$ this proves \eqref{fformula} in this range as well. Theorem~\ref{mainG} follows.

\section{Fixed aspect ratio}\label{fixed}

\subsection{Upper and lower transfers}

Translate one input point to the origin and normalize all nonzero position vectors. Apply Theorem~\ref{mainG} at width one with tolerance $\eta=\eps/(6\Phi^2)$. Restore the original norms and put the zero vector back at the origin. A tested squared distance changes by at most $2\Phi^2\eta=\eps/3$, since all norms are at most $\Phi$. Edges incident to the origin are exact. The common dilation of Section~\ref{rank} gives \eqref{local}. For $\eps>0$ the additive bound at tolerance $\eta$ is at most $C_\Phi F_\eps(L)$, because
\[
 \min\{S,\Delta/\eta\}\le 6\Phi^2 L,\qquad
 \min\{\eta^2 S,\eta\Delta\}\le\eps^2 L.
\]
At zero error use exact completion.

In the other direction we use the signed simplex construction of \cite[Lemma~7.1]{BD} with approximate distances on every pair used for the reconstruction. Let $p=p_\Phi$ and $\gamma$ be as in Theorem~\ref{mainB}. For a unit vector $u_v$ at a label $v$ use $2p$ points
\[
 x_{v,\sigma,j}=\sigma\sqrt\gamma\,u_v/2+z_{v,\sigma,j},
 \qquad \sigma=\pm1,\quad 1\le j\le p .
\]
For each $(v,\sigma)$ the $p$ vectors $z$ form a centered regular simplex of squared radius $1/2$. Its span is orthogonal to all the other simplex spaces and to all the $u_v$. For example use the vectors $e_j-\mathbf1/p$ scaled to the specified radius in a private copy of $\R^p$.

Within one simplex the squared distances on distinct points equal $p/(p-1)\le1+\gamma$. Across distinct simplices they equal
\[
 1+\gamma/2-(\gamma/2)\sigma\tau\ip{u_v}{u_w}.
\]
These all lie in $[1,1+\gamma]$. Test all distances within each group of $2p$ points and all distances between groups on each input edge. For output points $y$ define
\[
 \widehat u_v=\frac1{p\sqrt\gamma}
       \sum_{\sigma,j}\sigma y_{v,\sigma,j}.
\]
The weights sum to zero, so the pairing of two such combinations equals minus one half the weighted double sum of squared distances. This is true within a single group as well. The input combination equals $u_v$. The sum of absolute weights is $2/\sqrt\gamma$ and squared distance errors are at most $6\eps$ for $0\le\eps\le1$. Therefore
\[
 \left|\ip{\widehat u_v}{\widehat u_w}
          -\ip{u_v}{u_w}\right|\le12\eps/\gamma
\]
on tested pairs and on the diagonal. For $\eps/\gamma$ sufficiently small, normalizing these combinations gives additive correlation error at most $C\eps/\gamma$, also at most $1/2$ by a further restriction.

Choose the scalar problem with
\[
 n'=\lfloor n/(2p)\rfloor,\qquad
 \Delta'=\lfloor(\Delta+1)/(2p)\rfloor-1 .
\]
Then $3\le\Delta'\le n'-1$ when $\Delta\ge8p-1$, and $2p(\Delta'+1)-1\le\Delta$. The unused vertices may be single isolated points from fresh simplex groups. This preserves all aspect bounds. Both $n'$ and $\Delta'$ are within factors depending only on $\Phi$ of the original quantities. Apply Theorem~\ref{mainG} in the real scalar case, taking the tolerance $C\eps/\gamma$. Multiplying any of $n,\Delta,\eps$ by factors bounded above and below in terms of $\Phi$ changes the stated minimum by at most such factors. For the logarithm this follows from $\log(2+cx)\asymp_c\log(2+x)$ for every $c>0$. At zero error use the exact scalar claim.

For $\eps$ above the fixed threshold depending on $\Phi$, take $n$ equilateral points and test a clique of size $\Delta+1$. The images on that clique have separation at least one and diameter at most two. Packing radius-$1/2$ balls gives $m\ge\log(\Delta+1)/\log5$. This suffices since $F_\eps(L)\lesssim_\Phi\log(2+\Delta)$ in this range.

\subsection{A degree-three construction with aspect at most 160}

For $\Phi\ge160$ the remaining degrees satisfy $3\le\Delta<15$ because $p_\Phi=2$. We prove
\begin{equation}\label{shortclaim}
 M_{160}(n,3,\eps)\gtrsim\min\{\sqrt n,1/\eps\}
\end{equation}
with an absolute constant. This is enough throughout the remaining degree range.

For every ordered pair $ij$ of distinct indices in $[k]$, use the line
\[
 x_{ij}(t)=f_{ij}+(t-73)e_i ,
\]
where all the $f_{ij}$ and $e_i$ are mutually orthonormal. Each line carries at most $21$ segments, at coordinates $[7h,7h+6]$ for successive $h$ starting at zero. Include the seven integer points in each segment and test its six unit steps. Call the first segment the anchor and test its endpoint distance six.

For fixed $i$ connect its $k-1$ lines by $T_{k-1}$. Each line uses one further segment for each incident edge, in any order. For an edge of $T_{k-1}$ take the assigned segments on the two lines. Connect their two left endpoints and their two right endpoints. Test both diagonals as well. Thus each endpoint uses two cross edges, and on these segments the endpoint distance along the line is constrained only by the six steps.

On successive segments on the same line, use local positions $4,5$ in the earlier and $1,2$ in the later. Test the two pairs $(4,2)$ and $(5,1)$ across these segments. For every $\{i,j\}$ compare anchors on lines $ij$ and $ji$ by tests at the same position $1,2,3$ on both anchors, giving three further edges. Figure~\ref{fig:short} shows the local incidence pattern.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.76cm,y=.78cm]
\foreach \j in {0,7}{
 \draw[sea,very thick] (\j,0)--(\j+6,0);
 \foreach \i in {0,...,6}{
   \fill[ink] (\j+\i,0) circle (2.2pt);
   \ifnum\j=0
   \node[below,font=\scriptsize] at (\j+\i,-.08){$\i$};
   \else
   \ifnum\i=1 \node[below,font=\scriptsize,fill=white,inner sep=.5pt] at (\j+\i,-.12){$1$};\fi
   \ifnum\i=2 \node[below,font=\scriptsize,fill=white,inner sep=.5pt] at (\j+\i,-.12){$2$};\fi
   \fi
 }}
\draw[rust,thick] (4,0) to[bend left=55] (9,0);
\draw[rust,thick] (5,0) to[bend left=45] (8,0);
\draw[ink,thick] (0,0) to[bend right=49] (6,0);
\foreach \i in {1,2,3}{
 \draw[rust,densely dashed,thick] (\i,0)--(\i,1.25);
}
\node[font=\small,text=rust] at (2,1.68){opposite anchor};
\draw[ink,thick] (7,0)--(7,-2.4)--(13,0)--(13,-2.4)--cycle;
\draw[sea,very thick] (7,-2.4)--(13,-2.4);
\foreach \i in {7,...,13}{\fill[ink] (\i,-2.4) circle (2.2pt);}
\node[font=\small] at (10,-2.94){paired segment};
\node[font=\small] at (3,-2.25){anchor};
\end{tikzpicture}
\caption{The degree-three test graph near an anchor. The two upper arcs compare successive segments. An assigned segment is coupled to its partner by four edge tests. The drawing records incidences only.}
\label{fig:short}
\end{figure}

Every endpoint has degree at most three. An interior point has two path neighbors and at most one other test. In particular a segment with a predecessor and a successor uses disjoint sets of interior positions for them. Positions $1,2,3$ of the anchor are free for the opposite-anchor comparisons. There are at most $147k(k-1)$ points. The coordinates $t$ lie between zero and $146$. Distances on the same line are at least one and at most $146$. Different lines have orthogonal private offsets, giving separation at least $\sqrt2$ and squared distance at most $2+146^2<160^2$.

\subsection{Reading the anchor directions}

Suppose first that $\eps$ is sufficiently small. For two assigned segments with output endpoints $a,b$ and $c,d$ in increasing order, the quadrilateral identity reads
\begin{align*}
 \|(b-a)-(d-c)\|^2
 &=\|a-b\|^2+\|c-d\|^2+\|a-c\|^2+\|b-d\|^2\\
 &\hspace{8mm}-\|a-d\|^2-\|b-c\|^2.
\end{align*}
The input value is zero because both displacements are $6e_i$. The first two output lengths admit upper bounds $6(1+\eps)$ from their paths. The two other positive terms come from tested edges and the diagonals cannot contract. Since all input lengths are bounded, the right side is at most $C\eps$. Moreover each of the two squared segment lengths must be at least $36-C\eps$ by nonnegativity and the upper bounds on the other three positive terms. An anchor has the same lower bound by its endpoint test.

If $z_1,\dots,z_6$ are output steps along a segment and $\bar z$ is their mean, then
\[
 \sum_{s=1}^6\|z_s-\bar z\|^2=
    \sum_{s=1}^6\|z_s\|^2-\frac{\|\sum_s z_s\|^2}6
   \le C\eps .
\]
The mean has length $1+O(\eps)$ and the means on paired segments differ by $O(\sqrt\eps)$ by the quadrilateral identity.

For successive segments consider the three steps through local positions $4,5,1,2$ in that order. Their input lengths $l_s$ sum to the input distance of the endpoints, which is tested. The weighted variance identity gives, for their output steps $z_s$,
\[
 \sum_s l_s\left\|\frac{z_s}{l_s}
       -\frac{\sum_t z_t}{\sum_t l_t}\right\|^2
 =\sum_s\frac{\|z_s\|^2}{l_s}
     -\frac{\|\sum_s z_s\|^2}{\sum_s l_s}
 \le ((1+\eps)^2-1)\sum_s l_s .
\]
Thus the first and last unit steps differ by $O(\sqrt\eps)$, so the same holds for the two segment means. There are at most twenty such transitions on any line. Let $v_{ij}$ be its normalized anchor mean. On edges of $T_{k-1}$ we get
\[
 \|v_{ij}-v_{i\ell}\|^2\lesssim\eps .
\]

On an anchor the output at each of $t=1,2,3$ equals the initial output plus $tv_{ij}$ up to $O(\sqrt\eps)$. For opposite anchors the three tested squared distances therefore differ from the values of a quadratic polynomial in $t$ by $O(\sqrt\eps)$, since the actual tested lengths are bounded. The quadratic coefficient is $\|v_{ij}-v_{ji}\|^2$. In the input the corresponding coefficient is two. Taking second differences and using the $O(\eps)$ errors in the three measured squares gives
\[
 |\ip{v_{ij}}{v_{ji}}|\lesssim\sqrt\eps .
\]
Lemma~\ref{means} now applies with $R=1$, $\alpha=C\eps$ and $\sigma=C\eps$. It gives $m\gtrsim k/(1+k\eps)$. Take the largest $k$ with $147k(k-1)\le n$ and place unused points at fresh orthogonal unit vectors. Small $n$ with no such $k\ge2$, or $\eps$ above the small threshold, requires only one tested edge for \eqref{shortclaim}. This completes Theorem~\ref{mainB}, including its zero-error assertion, and hence also Theorem~\ref{mainE}.

\section{Long distances and short links}\label{long}

For variable aspect ratio, simply rescaling the construction of Section~\ref{fixed} gives no improvement. We need two different scales in one point set. Long distances reveal inner products, while short tests between copies force agreement on the smaller absolute scale $\sqrt\eps$. Dividing the recovered positions by a length comparable to $\Phi$ will make this agreement useful.

Here a port is a label carrying a real unit vector $x$. It may participate in two kinds of tests. A \emph{link} joins ports carrying the same input vector. A \emph{comparison} requests the inner product of the two input vectors. We count both if both types occur on a pair. Put
\[
 R_0=\Phi/8,\qquad \rho=\sqrt\eps/\Phi.
\]

\begin{lemma}[Realization of the two types of test]\label{longport}
There are absolute constants $C_0,C_2$ with the following properties for $\Phi\ge C_0$ and $0<\eps\le1$. One can replace each port by at most $C_2$ distinct points and impose \eqref{local} on a simple graph, with all input distances in $[1,\Phi]$. From any realization one can read a vector $v_i$ at every port in the output space such that
\begin{align}
 \|v_i-v_j\| &\le C_2\rho &&\text{on links},\label{link}\\
 \big|\|v_i\|^2-1\big| &\le C_2\beta &&\text{at all ports},\notag\\
 |\ip{v_i}{v_j}-\ip{x_i}{x_j}|&\le C_2\beta &&\text{on comparisons}.\notag
\end{align}
The following alternatives hold.
\begin{enumerate}
\item If the combined degree of a port is at most $\Delta/16$ and $\Delta\ge16$, four points per port suffice, the degree of the resulting graph is at most $\Delta$, and $\beta=\eps$.
\item If the combined degree is at most $60$, the resulting graph can have degree at most three, with $\beta=\eps+\rho$.
\end{enumerate}
\end{lemma}

\subsection{The four-point realization}

Use two signed locations $c=\sigma R_0 x$ at each port, $\sigma=\pm1$. To each location attach its own private unit vector $f$, orthogonal to all input vectors and all other private vectors. Place two points $c+f,c-f$ there and test their distance. For each of the following pairs of locations we use all four cross distances as tests.
\begin{itemize}
\item the two signs at a port,
\item every combination of the signs in a comparison,
\item like signs in a link.
\end{itemize}
If a test occurs twice keep a single edge. Each point has at most three neighbors at its own port and at most four per other incident test. This is at most $3+4\Delta/16\le\Delta$. Distinct points have distance at least one by the private coordinates, and at most $2R_0+2\le\Phi$.

The mean of the four squared cross distances between two pairs is the squared distance between their midpoints plus the squared half-lengths of the two pairs. This follows by writing the points as $a\pm u,b\pm w$ and averaging. The squared half-lengths are recovered to $O(\eps)$ by the within-pair tests. Thus the squared distance between the two output midpoints differs from its input value by $O(\eps R_0^2)$. For like signs on a link the input locations coincide and the cross distances are bounded by two. The squared midpoint distance is then only $O(\eps)$.

Denote the output midpoints at the two signs by $a_{i,+},a_{i,-}$. Read
\begin{equation}\label{signed}
 v_i=(a_{i,+}-a_{i,-})/(2R_0).
\end{equation}
The midpoint bound for like signs gives \eqref{link} on links. The squared length of the signed difference before division is $4R_0^2+O(\eps R_0^2)$. For two different ports the signed combination of the four squared midpoint distances is $-2$ times the inner product of their signed differences. This gives all claims of the first alternative.

\subsection{Degree three with private lines}

Keep the signed locations and the private directions $f$, but use several points on the line $c+t f$ of each location. There are two tasks on the lines. A link connects two like-signed locations by a short comparison. Long comparisons are needed between opposite signs within one port and for all four sign pairs in each port comparison. Each line participates in at most $121$ long comparisons and at most $60$ short ones.

Give every long comparison an integer color from $1$ through $241$ so that those at the same line have different colors. Greedy coloring works since an edge conflicts with at most $240$ previously colored edges. At each line assign its short comparisons distinct indices from $242$ through $301$. The indices for a short comparison need not agree between its lines. For a long comparison use the same color at both ends.

For each occupied index $j$ put $r=20j$ and place the $22$ points with offsets
\[
 t=\pm r,\ \pm(r+1),\ \ldots,\ \pm(r+10).
\]
Call these points a block. Test consecutive steps along the two rays in each block and test the outer span between $-(r+10)$ and $r+10$. In a block designated for a long comparison test the inner span between $-r$ and $r$. In one designated for a link, join both inner points by all four edges to the two inner points of the partner block. Take $C_0$ sufficiently large that all offsets have absolute value at most $R_0$. Points on the same line have separation at least one and points on different lines are separated by their private offsets. All norms are at most $2R_0$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.415cm,y=.9cm]
\foreach \i in {0,...,10}{
 \foreach \s in {-1,1}{
 \fill[ink] ({\s*(\i+2)},0) circle (2pt);
 }}
\draw[sea,very thick] (-12,0)--(-2,0) (2,0)--(12,0);
\draw[ink,thick] (-12,0) to[bend left=24] node[above,font=\small]{outer span} (12,0);
\draw[rust,thick] (-2,0) to[bend left=40] (2,0);
\foreach \i in {-1,1}{
 \node[font=\small] at ({\i*2},-.35){\ifnum\i<0 $-r$\else $r$\fi};
 \draw[sea,thick,dashed] ({\i*3},0)--({\i*3},-.75);
 \draw[sea,thick,dashed] ({\i*4},0)--({\i*4},-1.05);
}
\foreach \i in {6,7,8}{\draw[rust,thick] (\i,0)--(\i,-1.15);}
\node[text=rust,font=\small] at (7,-1.55){three tests};
\node[text=sea,font=\small] at (-5,-1.55){adjacent blocks};
\end{tikzpicture}
\caption{A block for a long comparison. The break in the line represents the interval $(-r,r)$. The offsets $r+4,r+5,r+6$ have a common index at the other end. A link block replaces the inner span test by four tests joining the two inner pairs.}
\label{fig:block}
\end{figure}

For successive occupied indices on the same line, denote the two radii by $r,\widetilde r$. Join the points at $\pm(r+2)$ on the first block to those at $\pm(\widetilde r+1)$ on the next, matching signs. For every long comparison join the two associated blocks by three edges at equal positive offsets $r+4,r+5,r+6$, as shown in Figure~\ref{fig:block}. Inner endpoints have one ray edge and at most two other tests. Outer endpoints have one ray edge and an outer span edge. All other points have two ray edges and at most one additional edge, since the incoming and outgoing connections to adjacent blocks use different offsets. Thus degree three suffices. The number of points per port is at most $2\cdot181\cdot22$.

\subsection{Stability of a block}

Let $l$ be the output length of the inner span of a block. In a long comparison block, $l=2r+O(\eps)$ by its test. All constants in the offset estimates are absolute because $r\le6020$. In a link block the tested outer span and the ten unit steps on either ray imply
\[
 l\ge 2(r+10)-20(1+\eps)=2r-20\eps.
\]
Let $a,\widetilde a$ be the two output inner midpoints on a link. Its four cross distances in the input all have square $r^2+\widetilde r^2$. The midpoint identity gives
\begin{equation}\label{shortmid}
 \|a-\widetilde a\|^2+l^2/4+\widetilde l^2/4
       \le(1+\eps)^2(r^2+\widetilde r^2).
\end{equation}
The lower bounds on the two spans now give $l=2r+O(\eps)$ for both blocks and $\|a-\widetilde a\|=O(\sqrt\eps)$.

Within a block let $u$ be the unit vector from the negative outer endpoint toward the positive one in the output. We claim that the output point at any occupied offset $t$ has the form
\begin{equation}\label{linepoint}
 a+t u+e_t,\qquad
 \|e_t\|\lesssim\sqrt\eps,\qquad |\ip{e_t}{u}|\lesssim\eps ,
\end{equation}
with $a$ its inner midpoint. Traverse the negative ray in increasing order, the inner chord and then the positive ray. The sum of the step lengths is $2(r+10)+O(\eps)$, and the length of the displacement is at least $2(r+10)$ because of the outer test. The losses $\|z\|-\ip z u$ for the individual steps $z$ are nonnegative and sum to $O(\eps)$. The projection of each step onto $u$ is its original length up to $O(\eps)$, since the step lengths themselves have this accuracy. Its squared perpendicular component is at most $2\|z\|(\|z\|-\ip z u)=O(\eps)$. Summing over at most $21$ steps and subtracting the mean of the two inner endpoints proves \eqref{linepoint}.

\subsection{Synchronizing successive blocks}

Consider two successive blocks on the same line with output data $a,u$ and $a',u'$. Write $s=r+2$, $t=\widetilde r+1$. The two matching-sign edges have original length $|s-t|$. In the output the average of their squared lengths equals
\begin{align}
 &\|a-a'\|^2+(s-t)^2+st\|u-u'\|^2 \notag\\
 &\qquad+O\!\left(\eps+\sqrt\eps\big(\|a-a'\|+\|u-u'\|\big)\right).
 \label{sync}
\end{align}
Indeed the leading expression before the error is the average of $\|(a-a')\pm(su-tu')\|^2$. A cross term involving an error from the first block and the second direction satisfies
\[
 |\ip{e}{u'}|\le |\ip{e}{u}|+\|e\|\|u-u'\|
   \lesssim\eps+\sqrt\eps\,\|u-u'\|
\]
by \eqref{linepoint}. The other cross terms obey the displayed bound in \eqref{sync} by the same estimate or Cauchy--Schwarz. The measured average is at most $(1+\eps)^2(s-t)^2$. Since all offsets are bounded and $st\ge1$, absorbing the two linear errors into the positive squares yields
\[
 \|a-a'\|+\|u-u'\|\lesssim\sqrt\eps.
\]
There are at most $181$ blocks on any line. Pick one inner midpoint to represent that line. Every other inner midpoint on the line differs from it by $O(\sqrt\eps)$. In particular by \eqref{shortmid} the representatives at the two ends of a link differ by $O(\sqrt\eps)$.

\subsection{Reading a long comparison}

On the two lines of a long comparison, let the designated blocks have output data $a,u$ and $a',u'$. The three cross edges have squared lengths agreeing at $t=r+4,r+5,r+6$ with the polynomial
\[
 P(t)=\|(a-a')+t(u-u')\|^2
\]
up to $O(R_0\sqrt\eps)$ by \eqref{linepoint}. To justify this absolute error, the actual tested lengths are $O(R_0)$, hence the norms being squared in $P$ are also $O(R_0)$. The measured squares differ from the input squares by $O(\eps R_0^2)$. In the input the three samples lie exactly on the corresponding quadratic polynomial using the two input locations and private directions.

Lagrange interpolation at zero expresses the constant coefficient as the sum of the three samples times factors of the form $t_j t_k/((t_i-t_j)(t_i-t_k))$. These are absolutely bounded because the offsets are bounded integers and all three are distinct. Thus the squared midpoint distance differs from the original squared location distance by
\[
 O(R_0\sqrt\eps+\eps R_0^2).
\]
Replacing the two midpoints by their chosen line representatives adds only $O(R_0\sqrt\eps)$, since the distance between the midpoints is $O(R_0)$. Apply \eqref{signed} to the two representatives at each port. The estimates for squared norms and inner products follow by division by $R_0^2$ and polarization. The link estimate follows by division by $R_0$. This finishes Lemma~\ref{longport}.

In both alternatives extra isolated points may be added at fresh orthogonal unit vectors. Their mutual distances are $\sqrt2$, and their distances to the active points are in $[1,\Phi]$ by the norm bounds above.

\section{The inverse-square scale}\label{inv}

We prove the part of the lower bound in \eqref{var1} below $\eps^{-2}$. For the remainder of the argument fix $C_0$ as in Lemma~\ref{longport}, increasing it if necessary to be at least $160$. Use
\[
 p=\begin{cases}
   \lfloor\Delta/1024\rfloor,&\Delta\ge2048,\\
   1,&3\le\Delta<2048 .
 \end{cases}
\]
Thus $p\asymp\Delta$ with absolute constants. We use the four-point realization in the first range and the degree-three realization in the second range. Their respective values of $\beta$ in \eqref{link} satisfy
\begin{equation}\label{betavar}
 \beta^2\lesssim\eps^2+\rho^2/p,\qquad \rho^2\le\beta .
\end{equation}

Take $k$ groups of $p$ orthogonal unit vectors each, with all $kp$ vectors mutually orthogonal. For every $j\ne i$ use a copy of group $i$ labeled $ij$, with one port for each of its $p$ vectors. Compare every pair inside $ij$ and every pair across $ij,ji$. For fixed $i$ connect the $k-1$ copies by $T_{k-1}$, using links for corresponding vectors only. Each port participates in at most $2p-1+20$ tests. In the high degree range this is at most $\Delta/16$, and in the other range it is at most $21$. Hence Lemma~\ref{longport} applies.

The number of points is at most $4k(k-1)p$ in the high degree range. For $k=2$ this is at most $n$, since $p\le\Delta/1024$ and $\Delta<n$. Choose the largest $k$ with $4k(k-1)p\le n$. In the bounded degree range take the largest $k$ with $C_2k(k-1)\le n$. If there is no such $k\ge2$ then $S$ is absolutely bounded and one tested edge suffices. In all other cases $kp\asymp\sqrt{np}\asymp S$.

For sufficiently small $\eps$ the read vectors have norms between $1/2$ and two. Normalizing them preserves the link bound up to an absolute factor because normalization is Lipschitz on this annulus. It also retains the $O(\beta)$ bound on comparison errors. Concatenate the $p$ columns at group copy $ij$ into the output matrix $F_{ij}$. Then
\[
 \|F_{ij}^*F_{ij}-I\|_{\HS}^2,\quad
 \|F_{ij}^*F_{ji}\|_{\HS}^2 \lesssim p^2\beta^2.
\]
On a connecting edge of the copy graph the difference $D$ of the two matrices satisfies
\[
 \|D\|_{\HS}^2\lesssim p\rho^2,\qquad
 \|D\|_4^4\le\|D\|_{\HS}^4\lesssim p^2\rho^4\le p^2\beta^2 .
\]
Consequently Lemma~\ref{means} applies with $R=p$, $\alpha=C\rho^2$ and $\sigma=Cp\beta^2$. We obtain
\begin{align}
 m &\gtrsim \frac{kp}{1+k(\rho^2+p\beta^2)}
      \gtrsim \min\{kp,p/\rho^2,\eps^{-2}\}\notag\\
   &\asymp \min\{S,\Delta\Phi^2/\eps,\eps^{-2}\}
      =\min\{L_\Phi,\eps^{-2}\} .\label{varbase}
\end{align}
The middle inequality uses \eqref{betavar}. In the bounded degree case it is important that the extra error $\rho$ is squared in the trace estimate. In the high degree case the four-point construction has no such error in the comparison term. If it did, one could lose a factor of $p$ in the middle entry of the minimum.

\section[Displacements on copies]{Displacements on graphs of copies}\label{tails}

To pass above $\eps^{-2}$ we return to the redundant comparisons of Section~\ref{table}. We first quantify how well the many copies of one vector agree. The elementary tail estimate below uses only the expansion property and the cost of a link.

\subsection{Distributing the comparisons}

Choose $T$ sufficiently large with $T\le A=\eps^2 S$ and take $D,k$ as in \eqref{codeparam}, using $K$ a sufficiently large absolute constant. Use $p$ as in Section~\ref{inv} and divide each of the two lists into $h=\lceil k/p\rceil$ groups of size at most $p$. A letter or probe has one port for each opposite group. A comparison is made at the two ports indexed by the respective opposite groups. This requires $2kh$ ports, and every port participates in at most $\min\{k,p\}$ comparisons.

Within the $h$ copies of each letter or probe use the graph $T_h$ for links. In the high degree range include links for all pairs at graph distance at most $q$ in $T_h$, where $q$ is the largest integer with
\[
 \sum_{\ell=1}^q20^\ell\le\Delta/32 .
\]
Here $q\ge1$ and $q\asymp\log\Delta$. Even in a graph with cycles there are at most the indicated number of vertices within distance $q$ of a given vertex, excluding the vertex itself, by counting walks. The combined degree is at most $p+\Delta/32\le\Delta/16$. In the bounded degree range use $q=1$ and at most $21$ incident tests, so $q\asymp\log\Delta$ also in this range. The total number of points in Lemma~\ref{longport} is at most
\[
 2C_2kh\le2C_2(k+k^2/p)\le n
\]
for sufficiently small fixed $c$ in \eqref{codeparam}, since $k\le cS$, $S\le n$ and $p\gtrsim\Delta$. The assignment of edges and labels, including the choice of colors, may be fixed independently of the letters.

\begin{lemma}[Deviation from the mean]\label{concentration}
Let $A_i$ be the mean of the output vectors read at the copies of letter $i$, and $B_j$ the analogous mean for probe $j$. Except for at most $4k^2 T^{-4}$ comparisons, both vectors participating in a comparison are within
\begin{equation}\label{dev}
 H=C_3\rho\left(1+\frac{\log T}{\log\Delta}\right)
\end{equation}
of their respective means, with an absolute constant $C_3$.
\end{lemma}
\begin{proof}
Within a group of $h$ copies the link bound on the original edges of $T_h$ and \eqref{poincare} give mean squared distance from the group mean at most $C\rho^2$. Hence at least half the copies are within $C'\rho$ of the mean. Call that subset $U$. For $h=1$ the assertion is immediate.

Let $W_\ell$ be the set outside the $\ell$-neighborhood of $U$ in $T_h$. The closed one-neighborhood of $W_{\ell+1}$ is contained in $W_\ell$ and $|W_{\ell+1}|\le h/2$. Lemma~\ref{exp} gives
\[
 |W_\ell|\ge(1+1/10)|W_{\ell+1}|.
\]
Thus outside a fraction at most $T^{-4}$, vertices lie within $\lceil C''\log T\rceil$ steps of $U$. A shortest path can be traversed in jumps of at most $q$ steps, each covered by a link. Its output displacement is bounded by $C\rho$ per jump. Increasing $C_3$ proves \eqref{dev} on the stated fraction of ports.

There are $2k$ groups of $h$ ports. Even if every exceptional port participates in $\min\{k,p\}$ comparisons, the number of failed pairs is at most $2khT^{-4}\min\{k,p\}\le4k^2 T^{-4}$.
\end{proof}

\subsection{First use of the deviation estimate}

Suppose $b=\sqrt\eps\,\Phi\ge C_1$. We prove \eqref{var2}. When $A$ is sufficiently large choose
\[
 \log T=\min\{\log A,c_4 b\log\Delta\}
\]
for an absolute small $c_4>0$. Then $\rho=\eps/b$, so
\[
 H\le C_3\eps(1/C_1+c_4)\le\eps
\]
by taking $c_4$ small and $C_1$ large. The two alternatives of Lemma~\ref{longport} both have $\beta\le2\eps$. All vectors and their means have bounded norm. It follows that on every successful comparison from Lemma~\ref{concentration},
\[
 |\ip{A_i}{B_j}-\ip{x_i}{w_j}|\le C_5\eps .
\]
No description of the individual deviations is needed.

If every list had an output in dimension $\lfloor\lambda D\rfloor$, apply Corollary~\ref{bitbound} to the means. Some choice of the rounded vectors causes at most $k^2T^{-2}$ extra failures. For $K>3(C_5+1)$ the resulting table satisfies \eqref{tableerror} when $T$ is sufficiently large. The bit cost contradicts Lemma~\ref{description}. This shows that
\[
 M_\Phi\gtrsim \eps^{-2}\log T
   \gtrsim \min\{F_\eps(S),\eps^{-2}b\log\Delta\}
\]
in this range. For bounded $T$ the assertion follows from \eqref{varbase} because $\eps^2 L_\Phi=\min\{A,b^2\Delta\}$ and $b^2\Delta\ge1$. If $A$ is bounded the first requested term suffices, and if $A$ is large while $T$ is bounded, $b\log\Delta$ is bounded. This proves \eqref{var2}.

\subsection{Describing larger displacements}

Now put $t=\eps^2L_\Phi=\min\{A,\eps\Delta\Phi^2\}$. For bounded $t$ the estimate \eqref{varbase} suffices for \eqref{var1}. Suppose $t$ is large. If $\Phi\le t^{1/8}$, then
\[
 \min\{A,\eps\Delta\}\ge t^{3/4}.
\]
Theorem~\ref{mainB} at the single aspect bound $160$ gives $M_\Phi\gtrsim\eps^{-2}\log t$ by monotonicity. Its implicit constant at this fixed value is absolute.

It remains to handle $\Phi>t^{1/8}$. Set $T=\sqrt t$, which is at most $A$. The comparison accuracy in Lemma~\ref{longport} is $O(\eps)$ in the high degree case. In bounded degree, $\eps\Phi^2\ge t/\Delta$ implies $\rho/\eps=1/(\sqrt\eps\,\Phi)\le\sqrt{\Delta/t}$, so the same accuracy applies for large $t$. On the good pairs in Lemma~\ref{concentration} write the two vectors as $A_i+E$ and $B_j+F$, with
\[
 \|E\|,\|F\|\le H,\qquad
 H^2\lesssim\eps(\log T)^2/\Phi^2\le\eps
\]
for sufficiently large $T$. The term $\ip E F$ therefore costs at most $\eps$, and it suffices to reconstruct \eqref{truncatedpair} with $O(\eps)$ accuracy.

Assume once more that all lists have realizations in dimension $\lfloor\lambda D\rfloor$. Use Corollary~\ref{bitbound} on the means. If $h=1$ no other information is required. If $H\le\eps$, discard the two mixed terms since the means have bounded norm. Otherwise clip all deviations to the ball of radius $H$ and divide by $H$. This does not change the original deviations before division on good comparisons. Use Lemma~\ref{project} on these normalized vectors and the means at tolerance $\eps/H<1$, with
\[
 l=\lceil C(H/\eps)^2\log T\rceil.
\]
This recovers each mixed term on good pairs within $\eps$ except with probability at most $T^{-2}$ per term. The additional bit cost when $h>1$ and $H>\eps$ is
\begin{equation}\label{extra}
 O(kh H^2\eps^{-2}\log T)=o(kD).
\end{equation}
Indeed $h>1$ implies $k>p$ and $h\le2k/p\lesssim T/(\eps^2\Delta)$, whence
\[
 hH^2\lesssim\frac{T\log^2 T}{\eps\Delta\Phi^2}
                \le\frac{\log^2 T}{T}.
\]
This tends to zero uniformly once the other constants are fixed. In particular the decoder can be given the descriptions for \emph{all} ports. There is no need to record the exceptional set.

Choose $K$ above three times the total absolute error coefficient in the two uses of the deviation estimate, then $a,\eps_*$ as in Section~\ref{table} and $\lambda$ as in Corollary~\ref{bitbound}. All geometric estimates determining $K$ were independent of the table parameters. Take $c$ small enough for the point count and finally increase the threshold on $t$. On some choice of the descriptions, the number of failed entries is at most
\[
 4k^2 T^{-4}+3k^2 T^{-2}\le k^2 T^{-1/2}/16 .
\]
The total bit cost from the means and \eqref{extra} contradicts Lemma~\ref{description}. We conclude $M_\Phi\gtrsim\eps^{-2}\log T=\tfrac12\eps^{-2}\log t$ up to an absolute factor. Together with Section~\ref{inv} this proves \eqref{var1}.

Finally the first threshold inside \eqref{sufficientPhi}, multiplied by a sufficiently large constant, gives $\eps\Delta\Phi^2\ge A$ and hence $L_\Phi=S$. The second threshold gives $b\ge C_1$ and $b\log\Delta\gtrsim\log(2+A)$. Either suffices by the corresponding lower bound. This finishes Theorem~\ref{mainV}.

\section{Linear maps at fixed aspect}\label{linear}

Jain and Tu \cite[Section~1]{JT} point out the difficulty of obtaining bounds independent of $n$ with linear maps, in connection with \cite{JPV}. We show that testing disjoint components suffices for the full unrestricted order, even if all input points together have bounded aspect ratio. An orthogonal change of coordinates in a list of copies makes every distance nearly the same. A sum of squared lengths before and after this change recovers the hard instance.

\begin{lemma}[A global additive obstruction]\label{addobs}
There is an absolute $\eta_0>0$ such that for every $N\ge2$ and $0\le\eta\le\eta_0$, there is a list $z_1,\ldots,z_N$ in the Euclidean unit ball for which any vectors $y_i\in\R^m$ satisfying
\[
 \left|\|y_i-y_j\|^2-\|z_i-z_j\|^2\right|\le\eta
       \qquad(i\ne j)
\]
must have $m\gtrsim F_\eta(N)$.
\end{lemma}
\begin{proof}
Use the origin and $N-1$ orthogonal unit vectors first. Translating the image of the origin to zero, the remaining Gram matrix has diagonal entries in $[1-\eta,1+\eta]$ and off-diagonal entries of absolute value at most $3\eta/2$. The trace argument in \eqref{simplex} gives $m\gtrsim\min\{N,\eta^{-2}\}$ for $\eta\le1/2$. This suffices for bounded $\eta^2N$, including zero tolerance.

Otherwise use \eqref{codeparam} with $\eps$ replaced by $\eta$, $T=\eta^2N$ and $c=1/4$. Use the origin, $k$ letters and $k$ probes, padding the list by zeros. After translation the images have norms at most two and the cross inner products have additive error at most $3\eta/2$. If every list admitted dimension $\lfloor\lambda D\rfloor$, Corollary~\ref{bitbound} would describe these pairings with additional error at most $\eta$ outside $k^2T^{-2}$ positions for some choice of rounding. Take $K=30$ and the associated small tolerance bound in Lemma~\ref{sep}. This contradicts Lemma~\ref{description} for large $T$ and sufficiently small $\lambda$. Since $D\asymp F_\eta(N)$ in this regime, the claim follows.
\end{proof}

\subsection{Arranging the components}

Fix $\Phi>1$, put $\delta=(\Phi^2-1)/(\Phi^2+1)$ and let $q$ be a power of two with $q\ge4/\delta^2$ depending only on $\Phi$. Use the orthogonal sign matrix $U$ of order $q$ with entries $\pm1/\sqrt q$ and positive first column, obtained by Sylvester's recursion \cite{Syl}. Starting at $(1)$, replace $U$ by
\[
 2^{-1/2}\begin{pmatrix}U&U\\ U&-U\end{pmatrix}
\]
at each doubling. Index its columns by $0,\ldots,q-1$.

Let $N=\lfloor S/(8q)\rfloor$. When $N<2$ one tested edge in an equilateral input suffices up to a constant depending on $\Phi$. Otherwise partition the labels of a list from Lemma~\ref{addobs} into $h=\lceil N/\Delta\rceil$ groups of size at most $\Delta$. For each group take a block on its own labels with all pairs tested. For every two distinct groups take a block on their union with all pairs across the groups tested. Each label occurs in $h$ blocks. Every original pair is compared in exactly one block. Each block has maximum degree at most $\Delta$ and at most $2\Delta$ vertices.

For each block $B$ and label $i$ in it take private vectors $e_{B,i,j}$ for $1\le j<q$, all mutually orthonormal and perpendicular to the input list. In a block use $2q-1$ separate copies of its graph. In $q-1$ of them the points are $e_{B,i,j}$ for fixed $j$, and in the other $q$ they are
\begin{equation}\label{linmix}
 w_{B,i,l}=q^{-1/2}z_i+\sum_{j=1}^{q-1}U_{lj}e_{B,i,j},
 \qquad 1\le l\le q .
\end{equation}
All tests are within one copy of one block. The total point count is
\[
 (2q-1)Nh\le2q(N+N^2/\Delta)
       \le n/4+n/(32q)<n.
\]
Fill unused positions by fresh orthogonal unit vectors at isolated vertices.

\subsection{All distances and the recovered identity}

Each point has squared norm in $[1-1/q,1]$. Between distinct points the absolute inner product is at most $1/\sqrt q$. For two mixed points with the same block and label but different rows, row orthogonality gives the inner product $(\|z_i\|^2-1)/q$. For any other two mixed points the private parts are orthogonal, so the bound is $1/q$. Pairing a private coordinate vector with a mixed point gives either zero or an entry of $U$. Hence every distinct squared distance lies in
\[
 [2(1-2/\sqrt q),\,2(1+2/\sqrt q)].
\]
The lower endpoint is positive since $2/\sqrt q\le\delta<1$. A common scaling puts all distances in $[1,\Phi]$. Relative errors for a linear map are unchanged by undoing this scaling of its input.

For a comparison $i,i'$ in block $B$, any linear map $A$ satisfies
\begin{align*}
 \|A(z_i-z_{i'})\|^2
   &=\sum_{l=1}^q \|A(w_{B,i,l}-w_{B,i',l})\|^2\\
   &\quad-\sum_{j=1}^{q-1}\|A(e_{B,i,j}-e_{B,i',j})\|^2 .
\end{align*}
The first sum is obtained by orthogonal mixing of $q$ vectors, namely the image of the original difference and the $q-1$ images of the private differences. Orthogonality preserves their summed squared norms in every output dimension. The same identity holds with $A$ the identity. Each tested squared length before scaling is at most four, so at $0\le\eps\le1$ the error of each squared length is at most $12\eps$. Subtraction recovers every original squared distance to within $24q\eps$.

Choose the list in Lemma~\ref{addobs} at $\eta=24q\eps$ and set $c_\Phi=\eta_0/(24q)$. The output dimension of any admissible linear map is at least a constant times $F_\eta(N)\asymp_\Phi F_\eps(S)$. At zero tolerance this just uses $N\asymp_\Phi S$. The upper estimate from Section~\ref{rank} uses only the number of edges and holds also for $\Delta=1,2$. This proves Theorem~\ref{mainLin}.

\section{Consequences and scope}\label{discussion}

\subsection{An exact maximum degree}

The use of a degree cap leaves room for unused edges in the constructions. For all the extremal problems here the same answers hold if the graph is required to have maximum degree \emph{equal} to $\Delta$. To see this, add missing edges whenever both endpoints have degree less than $\Delta$, stopping as soon as one vertex has degree $\Delta$. If the maximum degree is still smaller, the graph was incomplete since $\Delta\le n-1$, and another edge can be added. All targets on added edges are determined by the original input, and the identity realization remains feasible. Adding conditions cannot lower the least dimension. This argument imposes no regularity condition on the remaining vertices.

\subsection{The two restrictions on the logarithm}

For scalar additive tests and for fixed aspect in the range of Theorem~\ref{mainB}, away from the exact endpoint the order is
\[
 \eps^{-2}\min\{t,\log(2+t)\},
 \qquad t=\min\{\eps^2\sqrt{n\Delta},\eps\Delta\}.
\]
At fixed degree the second term inside the inner minimum stays bounded, so there is no large logarithmic regime. The distinction between $\log(2+\eps\Delta)$ and $\log(2+\Delta)$ appears when both $\Delta$ and $1/\eps$ grow. For example, let $\Delta$ tend to infinity, take $\eps=(\log\Delta)/\Delta$ and $n=\Delta^3$. Then $t=\log\Delta$, and the cost is of order $\eps^{-2}\log\log\Delta$. Using only an upper bound of order $\eps^{-2}\log\Delta$ together with $L$ loses an unbounded factor.

The proportional problem with these same parameters and width one costs order $\Delta/\eps=\eps^{-2}\log\Delta$. The separation is caused by exact preservation of zeros under \eqref{prop}. When all inputs in the construction of Section~\ref{flower} have blocks in $\{0,I\}$, preservation of zeros eliminates the $p\varepsilon_Z^2$ term from the rank estimate. This explains why a proportional construction alone cannot prove the additive dimension law.

\subsection{An intermediate aspect range}

For fixed small $\eps$ and $\Delta=3$, let $n$ tend to infinity and let $\Phi=(\log n)^\theta$ with $0<\theta<1/2$. Then \eqref{var1} and \eqref{var2} give
\[
 c_\eps(\log n)^\theta\le M_\Phi(n,3,\eps)
        \le C_\eps(\log n)^{2\theta}.
\]
In this range the shorter descriptions of the group means give a stronger lower bound than $F_\eps(L_\Phi)$ alone. Determining the correct power, or an intermediate dependence, would quantify how much more than the fixed-aspect cost can be forced by short links. Likewise the exact transition near the equilateral metric is left between the sufficient conditions in Theorem~\ref{mainE}.

\end{document}